\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{needspace}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Domains of attraction for self-normalized dependent sums},pdfauthor={Zhenyu Sun}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{example}[theorem]{Example}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\1}{\mathbf 1}
\newcommand{\pto}{\xrightarrow{\mathbb P}}
\newcommand{\law}{\Rightarrow}
\newcommand{\N}{\mathcal N}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\nolinkurl{#1}}}}
\title{Domains of attraction for self-normalized dependent sums}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle
\vspace{-1.5em}

\begin{abstract}
For a strictly stationary $m$-dependent sequence we characterize asymptotic standard normality of $(\sum_{i=1}^n X_i)/(\sum_{i=1}^n X_i^2)^{1/2}$ without prior moment assumptions. The marginal must be centered and in the normal domain of attraction, and the sum of the truncated lag covariances must be negligible relative to the truncated second moment. The same conditions characterize a Brownian limit for the self-normalized partial sum process.

For regenerative sequences we give a one-cycle test under conditional moment bounds. Let $Z>0$ be the cycle energy and $D$ the signed cycle sum divided by $\sqrt Z$. When $D$ and $Z$ are independent, the criterion for a standard normal limit reduces to $\E D=0$ and $\E D^2=1$ if the truncated mean of $Z$ is slowly varying, and to $D\sim\N(0,1)$ otherwise. We construct a stationary sequence with geometrically decaying maximal correlations and marginal tail index $1<\alpha<2$ whose endpoint is asymptotically standard normal although no positive scalar normalization gives a Brownian limit. Independent randomization of the signs yields an explicit non-Gaussian limit with the same energy path.
\end{abstract}

{\footnotesize\tableofcontents}
\clearpage

\section{Introduction and main results}\label{sec:results}

Let $X_1,X_2,\ldots$ be real random variables. Write
\begin{equation*}
 S_k=\sum_{i=1}^k X_i,\qquad V_n^2=\sum_{i=1}^n X_i^2,\qquad
 M_n=\max_{1\le i\le n}|X_i|\,,
\end{equation*}
with $S_0=V_0=0$ and $V_n\ge0$. We study the endpoint and the path
\begin{equation*}
 T_n=S_n/V_n,\qquad W_n(t)=S_{\lfloor nt\rfloor}/V_n,\qquad 0\le t\le1\,.
\end{equation*}
We call a sum of squares an \emph{energy} and set ratios with zero denominator to zero unless stated otherwise. We write $B$ for standard Brownian motion and use $D[0,1]$ with the Skorokhod $J_1$ topology. A positive scalar divisor may depend on the whole sample but is the same at every time.

For i.i.d.\ observations, $T_n\law\N(0,1)$ forces $M_n/V_n\pto0$~\cite{GGM,LLSSX}. Under dependence a large observation may be accompanied by others of comparable size. If a block has sum $Y$ and energy $Q$, its contribution to the self-normalized sum is
\begin{equation*}
 \frac{Y}{V_n}=\sqrt{\frac{Q}{V_n^2}}\,\frac{Y}{\sqrt Q}\,.
\end{equation*}
The square of the first factor is the block's energy share. The second factor depends on the signs. When does a standard normal endpoint force $M_n/V_n\pto0$? How can the signs within a cluster preserve normality when this fails?

\subsection{Finite dependence}

For a strictly stationary sequence indexed by $\mathbb Z$ put
\begin{equation*}
 U_i(x)=X_i\1_{\{|X_i|\le x\}},\qquad L(x)=\E U_0(x)^2\,.
\end{equation*}
Slow variation means $L(cx)/L(x)\to1$ for every $c>0$. For $m$-dependence we require $\sigma(X_i:i\le k)$ and $\sigma(X_i:i\ge k+m+1)$ to be independent for every $k$.

\begin{theorem}[Finite-range characterization]\label{thm:main}
Let $(X_i)_{i\in\mathbb Z}$ be strictly stationary and $m$-dependent for
some fixed $m\ge0$, with $\Pp(|X_0|>0)>0$. The following are equivalent.
\begin{enumerate}
\setlength{\itemsep}{2pt}
\item $T_n\law\N(0,1)$.
\item $W_n\law B$.
\item $\E|X_0|<\infty$, $\E X_0=0$, $L$ is slowly varying and
\begin{equation}\label{eq:main-cov}
 \sum_{j=1}^m\Cov(U_0(x),U_j(x))=o(L(x))\,.
\end{equation}
\end{enumerate}
In particular, $T_n\law\N(0,1)$ implies $M_n/V_n\pto0$.
\end{theorem}

The converse starts with the endpoint limit alone, without any assumption on moments, symmetry or tail behavior. With finite variance,~\eqref{eq:main-cov} says that the positive-lag covariances sum to zero. For example, if $X_i=\epsilon_i+a\epsilon_{i-1}$ with centered i.i.d.\ innovations of variance one, $T_n$ converges to a centered Gaussian of variance $(1+a)^2/(1+a^2)$. At $a=-1$ the sums telescope. For $a\ne-1$ the block divisor in~\eqref{eq:mix-block} restores the standard Brownian limit.

For the converse we separate long blocks by gaps of length $m$. The retained pairs $(Y,Q)$ are independent, but usually $Y^2\ne Q$. We compare the moments of the ratio for a Poisson number of blocks with those obtained by replacing $Y$ by $\sqrt Q\,G$, where $G$ is standard normal and independent of $Q$. In the infinite-variance case, for each fixed block length $b$ the event that two observations exceed $\sqrt Q/b$ in magnitude more than $m$ positions apart contributes negligibly to $\E(1-e^{-sQ})$ as $s\downarrow0$. On the remaining blocks $|Y|/\sqrt Q$ is bounded independently of $b$. A high even moment then rules out a block with a nonvanishing energy share.

\subsection{Regenerative sequences}

Concatenate independent copies of a random cycle $(X_1,\ldots,X_L)$ with integer length $L\ge1$ and $\mu=\E L<\infty$, starting at a cycle boundary. The entries and the length may depend on each other. Let
\begin{equation*}
 Y=\sum_{i=1}^L X_i,\qquad Z=\sum_{i=1}^L X_i^2,\qquad D=Y/\sqrt Z\,,
\end{equation*}
where $\Pp(Z>0)>0$. We call $Y$ the cycle reward and $D$ its standardized reward, or mark. At a fixed number $m$ of cycles the ratio is a weighted sum of the marks, with weights $\sqrt{Z_i/\sum_{j=1}^m Z_j}$. The next criterion also applies at a fixed observation time, when the number of complete cycles is random.

For $G\sim\N(0,1)$ and integer $p\ge1$ define
\begin{equation*}
 \gamma_p=\E G^p,\qquad h(s)=\E(1-e^{-sZ}),\qquad
 I_p(x)=\int_0^x u^{p/2-1} e^{-u}\dd u\,.
\end{equation*}

\begin{theorem}[One-cycle moment criterion]\label{thm:cycle}
Suppose that for each integer $p\ge1$ there exists a finite constant $C_p$ such that
\begin{equation}\label{eq:markhyp}
 \E[|D|^p\mid Z]\le C_p\quad\text{almost surely}\,.
\end{equation}
Then $T_n\law\N(0,1)$ if and only if for every integer $p\ge1$,
\begin{equation}\label{eq:marktest}
 \E[(D^p-\gamma_p)I_p(sZ)]=o(h(s))\qquad(s\downarrow0)\,.
\end{equation}
For i.i.d.\ copies of a pair $(Y,Z)$ satisfying~\eqref{eq:markhyp}, with $Z\ge0$, $\Pp(Z>0)>0$ and $Y=0$ on $\{Z=0\}$, the tests also characterize convergence of $\sum_{i=1}^mY_i/(\sum_{i=1}^m Z_i)^{1/2}$ to the standard normal law.
\end{theorem}

The test allows dependence between $D$ and $Z$ and imposes no moment condition on $Z$. For instance, $I_2(u)=1-e^{-u}$, so the second test requires
\begin{equation*}
 \frac{\E[D^2(1-e^{-sZ})]}{\E(1-e^{-sZ})}\longrightarrow 1\,.
\end{equation*}
The factor $1-e^{-sZ}$ is bounded even if $\E Z=\infty$. When $D$ and $Z$ are independent and $Z>0$ almost surely,~\eqref{eq:marktest} factors and no extra moments are needed for cycles of finite mean length.

\Needspace{9\baselineskip}
\begin{corollary}[Normality dichotomy]\label{cor:dichotomy}
Suppose $Z>0$ almost surely and $D$ is independent of $Z$. Put $H_Z(x)=\E[Z\1_{\{Z\le x\}}]$.
\begin{enumerate}
\item If $H_Z$ is slowly varying, then $T_n\law\N(0,1)$ if and only if $\E D=0$ and $\E D^2=1$.
\item If $H_Z$ is not slowly varying, then $T_n\law\N(0,1)$ if and only if $D\sim\N(0,1)$.
\end{enumerate}
For i.i.d.\ pairs with $Z>0$ almost surely and $D$ independent of $Z$, the same dichotomy holds for a deterministic number of pairs provided $\E D^2<\infty$.
\end{corollary}

In the first case the largest weight tends to zero in probability. In the second, at least one weight stays away from zero with positive probability along a subsequence. Resampling the mark with the largest weight then transfers the Gaussian tail bound of the limiting sum to a symmetrized mark. This supplies the moments needed to apply Theorem~\ref{thm:cycle}.

\subsection{Geometric mixing}

An unbounded cycle length allows $D$ to be Gaussian even though $D^2\le L$. In the next example the tail of $L$ is exponential.

\begin{theorem}[A Gaussian endpoint with heavy-tailed marginals]\label{thm:counter}
For every $1<\alpha<2$ there is a strictly stationary centered sequence with geometrically decaying maximal correlations such that, for some $c>0$,
\begin{equation*}
 \Pp(|X_0|>x)\sim c x^{-\alpha},\qquad
 T_n\law\N(0,1)\,.
\end{equation*}
Yet $M_n/V_n$ does not converge to zero in probability. There is no sequence of positive random variables $A_n$ for which $S_{\lfloor n\cdot\rfloor}/A_n\law B$. The observations are functions of a stationary Markov chain whose transition kernel satisfies a three-step Doeblin minorization.
\end{theorem}

In this example an independent reassignment of the signs preserves the marginal law and the entire energy process. The endpoint then has a non-Gaussian limit of variance one, given explicitly in~\eqref{eq:resigned}.

\paragraph{Related work.}
Gin\'e, G\"otze and Mason~\cite{GGM} characterized the standard normal endpoint for i.i.d.\ observations, and Cs\"org\H{o}, Szyszkowicz and Wang~\cite{CSW} proved the corresponding invariance principle. For independent sequences see Shao~\cite{Shao}. Li et al.~\cite{LLSSX} derive maximal-term negligibility from asymptotic normality for rowwise independent triangular arrays. The block problem here differs because the denominator retains the sum of the individual squares inside each block.

For stationary sequences, Peligrad and Shao~\cite{PS} study variance estimators under a finite second moment and a central limit theorem. Balan and Kulik~\cite{BK} prove a weak invariance principle for $\phi$-mixing sequences under slow variation of the truncated second moment and conditions on truncated variances. Matsui and Mikosch~\cite{MM} treat Gaussian limits for time series regularly varying with index two, including $m$-dependent sequences. Theorem~\ref{thm:main} obtains the marginal domain condition from the endpoint limit itself.

Matsui, Mikosch and Wintenberger~\cite{MMW} describe how extremal clusters enter self-normalized limits for regularly varying time series. For independent marks, H\"ormann and Swan~\cite{HS} give normal approximation bounds for randomly weighted sums of the form arising at deterministic cycle counts. Our one-cycle criterion also treats dependent marks and energies. Giraudo and Voln\'y~\cite{GV} separate the ordinary central limit theorem from the weak invariance principle for a stationary $\beta$-mixing process. Theorem~\ref{thm:counter} concerns self-normalization with infinite marginal variance and rules out every scalar Brownian normalization.

\paragraph{Organization.}
Section~\ref{sec:mix} gives a tail obstruction for Brownian limits and a functional criterion under summable maximal correlations. Sections~\ref{sec:mellin} and~\ref{sec:finite} prove the block converse and Theorem~\ref{thm:main}. Section~\ref{sec:regen} proves Theorem~\ref{thm:cycle} and Corollary~\ref{cor:dichotomy} and treats within-cycle fluctuations. Section~\ref{sec:counter} constructs the process in Theorem~\ref{thm:counter}. Sections~\ref{sec:angular}--\ref{sec:general} examine path directions, conditional symmetry and the information available for normalization.

\section{Maximal correlations and the marginal tail}\label{sec:mix}

We first determine what follows once the largest observation is negligible. Let $(X_i)_{i\in\mathbb Z}$ be strictly stationary with $\Pp(|X_0|>0)>0$. Let $\rho(j)$ be the supremum of absolute correlations of nonconstant square-integrable functions of the past $(X_k)_{k\le0}$ and the future $(X_k)_{k\ge j}$, with value zero if the class is empty. Throughout this section,
\begin{equation*}
 \sum_{j\ge1}\rho(j)<\infty\,.
\end{equation*}
This includes finite dependence, even when $\rho(1)=1$. For large $x$ put
\begin{equation*}
 K(x)=\frac{1}{L(x)}\sum_{j\in\mathbb Z}\Cov(U_0(x),U_j(x))\,.
\end{equation*}
The numerator is the limiting variance per observation for sums truncated at $x$. Absolute convergence follows from the correlation bound, which also gives $0\le K(x)\le 1+2\sum_{j\ge1}\rho(j)$. Thus $K(x)$ measures how much dependence changes the variance at the truncation level. A second question is whether truncation can capture the full energy. We answer it by considering the partial sum at the midpoint after subtracting half the terminal sum.

\begin{theorem}[Summable maximal correlations]\label{thm:mix}
The following assertions are equivalent.
\begin{enumerate}
\item $S_{\lfloor n\cdot\rfloor}/V_n\law B$ in $D[0,1]$ with the
$J_1$ topology.
\item $S_n/V_n\law \N(0,1)$ and
$M_n/V_n\pto0$.
\item $L$ is slowly varying at infinity, $\E X_0=0$, and $K(x)\to1$.
\end{enumerate}
Moreover, $M_n/V_n\pto0$ alone implies slow variation of $L$. When $L$ is slowly varying, the scalar and functional
limits are equivalent. If $S_{\lfloor n\cdot\rfloor}/A_n
\law B$ for some positive random variables $A_n$, then $L$ is slowly
varying and $\E X_0=0$.

Suppose in addition that $\liminf_{x\to\infty}K(x)>0$. Then existence
of such a denominator is equivalent to slow variation of $L$ and
$\E X_0=0$. One may use any deterministic integer block lengths
$\ell_n\to\infty$, $\ell_n=o(n)$, and the data-dependent denominator
\begin{equation}\label{eq:mix-block}
 A_n^2=\sum_{I\in\mathcal I_n}\bigg(\sum_{i\in I}X_i\bigg)^2\,,
\end{equation}
where $\mathcal I_n$ partitions $\{1,\ldots,n\}$ into consecutive blocks
of length $\ell_n$, with a possibly shorter last block. Set $A_n=1$
if the right side vanishes.
\end{theorem}

\begin{proof}
\emph{Forcing the tail condition.}
Write $p_x=\Pp(|X_0|>x)$.
The correlation bound gives, for every square-integrable $f(X_0)$
and all deterministic $a_i$,
\begin{equation}\label{eq:mix-var}
 \Var\bigg(\sum_{i=1}^n a_i f(X_i)\bigg)
 \le C\Var(f(X_0))\sum_{i=1}^n a_i^2\,.
\end{equation}
If $x^2p_x=o(L(x))$ fails, take $x\to\infty$ along a sequence with
$x^2p_x\ge cL(x)$ and $n=\lfloor1/p_x\rfloor$.
The count $N=\sum_{i=1}^n\1_{\{|X_i|>x\}}$ has mean tending
to one and bounded second moment by~\eqref{eq:mix-var}. Thus
$\Pp(N\ge1)$ is bounded below. Put $k=\lfloor n/2\rfloor$,
$R=\sum_{i=1}^n(\1_{\{i\le k\}}-k/n)U_i(x)$.
We have $\E R=0$, $\E R^2\le CnL(x)\le C'x^2$ and
$\E\sum_{i=1}^n U_i(x)^2\le C'x^2$. Consequently, for fixed sufficiently
large $D$ the event
\begin{equation*}
 1\le N\le D,\qquad |R|\le Dx,\qquad
 \sum_{i=1}^n U_i(x)^2\le Dx^2
\end{equation*}
has probability at least $\delta>0$. On this event
$V_n^2\le 2D M_n^2$ and $|S_k-(k/n)S_n|\le 2D M_n$.
The first bound rules out $M_n/V_n\pto0$. For any Brownian functional limit
with denominator $A_n$, continuity gives $M_n/A_n\pto0$. The second
bound would give an atom of mass at least $\delta$ at zero in the
limiting midpoint bridge, whose law is $\N(0,1/4)$. This follows by
taking closed intervals about zero and then shrinking them.
Hence $x^2p_x=o(L(x))$. Since
$0\le L(ax)-L(x)\le a^2x^2p_x$ for fixed $a>1$, $L$ is slowly varying.
The dyadic bound below gives $\E|X_0|<\infty$. Under either normal limit the mean must vanish by ergodicity (which follows from $\rho(j)\to0$), since otherwise
$S_n$ would have asymptotically deterministic sign.

\emph{Reduction to truncated rows.}
Suppose $L$ is slowly varying. Choose $b=b_n$ regularly varying with index $1/2$ such that $b^2\sim nL(b)$ by asymptotic inversion~\cite[Theorem~1.5.12]{BGT}. We claim that
\begin{equation}\label{eq:truncated}
 n p_b=o(1),\qquad n\E[|X_0|\1_{\{|X_0|>b\}}]=o(b),\qquad
 n\E U_0(b)^4=o(b^4)\,.
\end{equation}
Indeed, for any sufficiently large $x$,
\begin{equation*}
 \frac{x^2p_x}{L(x)}
 \le \frac{x\E[|X_0|\1_{\{|X_0|>x\}}]}{L(x)}
 \le \sum_{j\ge0}2^{-j}\frac{L(2^{j+1}x)-L(2^jx)}{L(x)}\,.
\end{equation*}
Each summand vanishes in the limit and is bounded by $C2^{-j/2}$, since eventually $L(2y)\le\sqrt2 L(y)$. Splitting the fourth moment at $\varepsilon b$ bounds it by $\varepsilon^2 b^2 L(b)+b^2[L(b)-L(\varepsilon b)]$. This proves~\eqref{eq:truncated}. Apply~\eqref{eq:mix-var} to $U_i(b)^2$ and use the union bound at $\varepsilon b$. We obtain $V_n^2/b^2\pto1$ and $M_n/b\pto0$, regardless of the mean.

Now assume $\E X_0=0$. For $Y_i=U_i(b)-\E U_i(b)$ the partial sums can replace $S_k$
uniformly for $k\le n$ up to $o_{\Pp}(b)$. We show that on any
subsequence with $K(b_n)\to v$,
\begin{equation}\label{eq:mix-limit}
 S_{\lfloor n\cdot\rfloor}/b_n\law\sqrt v\,B\,.
\end{equation}

\emph{Martingale approximation.}
Write $\E_i$ for conditioning on $\sigma(X_j:j\le i)$. Set
\begin{equation*}
 H_i=\sum_{j\ge1}\E_i Y_{i+j},\qquad
 D_i=Y_i+H_i-H_{i-1}\,.
\end{equation*}
The series converges in $L^2$ since
$\|\E_iY_{i+j}\|_2\le\rho(j)\sqrt{L(b)}$.
The $D_i$ are martingale differences and both $H_i,D_i$ have
$L^2$ norms at most $C\sqrt{L(b)}$. For $Z_i=Y_i,H_i,D_i$ and every
$\varepsilon>0$,
\begin{equation}\label{eq:mix-lin}
 n\E[Z_0^2\1_{\{|Z_0|>\varepsilon b\}}]/b^2\to0\,.
\end{equation}
For $Y_i$ this follows from the fourth moment estimate. For any finite
partial sum defining $H_i$ it follows by conditional Jensen and the
same estimate. The remaining series has squared norm bounded by
$L(b)(\sum_{j>m}\rho(j))^2$ after $m$ terms. This proves the claim by
$|z|^2\1_{\{|z|>a\}}\le
4|z-w|^2+4|w|^2\1_{\{|w|>a/2\}}$, and the same reasoning
applies to $D_i$. Thus the expected squared maximum of $|H_i|/b$ or
$|D_i|/b$ over $0\le i\le n$ tends to zero.

\emph{Quadratic variation.}
We verify for every $t\in[0,1]$ that
\begin{equation}\label{eq:mix-clock}
 b^{-2}\sum_{i=1}^{\lfloor nt\rfloor}D_i^2-tK(b)\pto0\,.
\end{equation}
Partition the summation range into consecutive blocks $I$ of fixed
length $m$, allowing a shorter last block. Write $D(I)=\sum_{i\in I}D_i$
and similarly $Y(I)$. The difference between $\sum_I D(I)^2$ and
$\sum_i D_i^2$ is $2\sum_i D_i P_i$, where $P_i$ is the sum of preceding
$D_j$ in the same block. Since $m$ is fixed,
$\max_i|P_i|/b\pto0$. Replacing $P_i$ by
$P_i\1_{\{|P_i|\le\varepsilon b\}}$ changes the sum with
vanishing probability, and the resulting sum divided by $b^2$ has
second moment bounded by $C\varepsilon^2$ by martingale orthogonality.
Thus the difference is $o_{\Pp}(b^2)$.
The telescoping $H$ terms give
\begin{equation*}
 b^{-2}\sum_I \E|D(I)-Y(I)|^2\le C(1/m+1/n)\,.
\end{equation*}
By Cauchy--Schwarz and~\eqref{eq:mix-var}, replacing $D(I)^2$ by
$Y(I)^2$ in the normalized sum costs $O(m^{-1/2}+n^{-1/2})$ in $L^1$.
The sum of $Y(I)^2$ divided by $b^2$ concentrates about its mean for
fixed $m$. Indeed its variance is at most
$C_m n\E Y_0^4/b^4=o(1)$ by summing the correlations for disjoint
blocks, using $\rho((j-1)m+1)$ at block lag $j\ge1$.
Its mean differs from $tK(b)$ by at most
\begin{equation*}
 o(1)+2\sum_{j\ge1}\min(j/m,1)\rho(j)\,.
\end{equation*}
Sending $m\to\infty$ proves~\eqref{eq:mix-clock}.
The estimates also hold on any fixed compact time interval, by extending the rows. In particular~\eqref{eq:mix-lin} makes the expected maximum jump of the normalized martingale tend to zero. The martingale functional central limit theorem
\cite[Theorem~2.1(i)]{Whitt} and the negligible maximum coboundary
give~\eqref{eq:mix-limit}, including the case $v=0$. In later applications on a finite interval, the same theorem applies by continuing the martingale beyond the endpoint with an independent Brownian motion of the prescribed variance rate.

Assertion (1) implies (2) by continuity of Brownian paths. By
\eqref{eq:mix-limit} and $V_n/b_n\pto1$, (2) forces $K(b_n)\to1$.
For $x/y\to1$ with $y\to\infty$ the squared $L^2$ distance between
$U_0(x)$ and $U_0(y)$ equals $|L(x)-L(y)|=o(L(y))$.
The summable correlation bound therefore gives $K(x)-K(y)\to0$.
Since $b_{n+1}/b_n\to1$, the first $b_n$ at least $x$ satisfies $b_n/x\to1$. This extends the conclusion to all $x\to\infty$, proving (3).
The implication (3) $\Rightarrow$ (1) follows from $V_n/b_n\pto1$ and~\eqref{eq:mix-limit}.

\emph{Observable normalization.}
For the blocks in~\eqref{eq:mix-block},~\eqref{eq:mix-limit} and the
martingale approximation imply $\max_i|P_i|/b\pto0$ along each
subsequence with convergent $K(b_n)$, by continuity of the limit and
$\ell_n/n\to0$. The martingale transform estimate for the cross terms therefore
applies also to growing blocks. The telescoping bound now gives $b^{-2}\sum_I\E|D(I)-Y(I)|^2=O(1/\ell_n+1/n)=o(1)$. With
probability tending to one no truncation occurs, and the squared
centering errors divided by $b^2$ sum to at most
$n\ell_n(\E U_0(b))^2/b^2=o(1)$. Hence the unmodified right side
of~\eqref{eq:mix-block} divided by $b^2$ equals $K(b)+o_{\Pp}(1)$.
When $\liminf K>0$ the zero convention is immaterial. Every
subsequence has a further subsequence on which the normalization
gives standard Brownian motion, proving the assertion.
\end{proof}

\section{Independent blocks with a separate energy}\label{sec:mellin}

For independent blocks the denominator records the energy of each block, while the numerator records its signed sum. We compare each sum with a Gaussian of variance equal to that energy. Conditional on the energies the comparison statistic is exactly standard normal whenever the total energy is positive. The difficulty is to recover information about a single block from convergence of the whole ratio.

Consider a pair $(Y,Q)$ with $Q\ge0$, $\Pp(Q>0)>0$ and
$|Y|\le C\sqrt Q$ for some finite $C$. For i.i.d.\ pairs let
\begin{equation*}
 R_k=\frac{Y_1+\cdots+Y_k}{\sqrt{Q_1+\cdots+Q_k}},\qquad
 R_0=0,\qquad h(s)=\E(1-e^{-sQ}),\quad s>0\,.
\end{equation*}
Put $g_j(s)=\E[(\sqrt sY)^j e^{-sQ}]$ for integers $j\ge1$.
In particular $h$ is strictly increasing and $s h'(s)\le h(s)$.
All integrals below with $\dd\log s$ use $\dd s/s$.

\begin{lemma}[Tight ratios and integrability]\label{lem:tilt}
If $R_k$ is tight, then $|g_1(s)|=O(h(s))$ as $s\downarrow0$.
This last estimate implies $\sup_k\E|R_k|^p<\infty$ for every $p>0$.
\end{lemma}
\begin{proof}
For $k=\lfloor1/h(s)\rfloor$ change the law of each pair by the density
$e^{-sQ}/(1-h(s))$. The product density is bounded by $(1-h)^{-k}$
and thus uniformly bounded as $s\downarrow0$. Under this law $R_k$
is tight, $s\sum Q_i$ has bounded mean, and $\sqrt s\sum Y_i$ has
bounded variance by $|Y|^2\le C^2Q$. The scaled reward sum is tight by factorization
as $R_k\sqrt{s\sum Q_i}$, so its tilted mean $kg_1/(1-h)$ is bounded.

For $j\ge2$, $|g_j(s)|\le C_j s h'(s/2)$, by the exponential cutoff.
In particular, for all $T>0$,
\begin{equation}\label{eq:primitive}
 |g_j(T)|+\int_0^T |g_j(s)|\dd\log s\le C_j h(T)\,.
\end{equation}
This also holds for $j=1$. The pointwise bound extends away from zero
by boundedness, and differentiating gives
\begin{equation*}
 s g_1'(s)=g_1(s)/2-\E[\sqrt sY\,sQ e^{-sQ}]\,.
\end{equation*}
The last term is bounded in absolute value by $C' s h'(s/2)$.
Integrate the identity for the almost everywhere derivative of $|g_1|$ on $[a,T]$ and let $a\downarrow0$. Since $g_1(0+)=0$, this gives
\begin{equation*}
 \frac12\int_0^T |g_1(s)|\dd\log s
 \le |g_1(T)|+
 \int_0^T\big|\E[\sqrt sY\,sQ e^{-sQ}]\big|\dd\log s
 \le C' h(T)\,.
\end{equation*}
For each $c>0$,~\eqref{eq:primitive} gives
\begin{equation}\label{eq:weight}
 r\int_0^\infty e^{-crh(s)}|g_j(s)|\dd\log s\le C_{c,j},\qquad r\ge1\,.
\end{equation}
Indeed the cumulative mass of $r|g_j|\dd\log s$ where $rh\le u$ is
at most $C_j u$. Sum over successive unit intervals of $u$.

For even $p\ge2$ expand the numerator of $R_k^p$ and integrate the
reciprocal power of its energy using the gamma integral. With $\pi$
running over partitions of $\{1,\ldots,p\}$, $l=|\pi|$, the result is
\begin{equation*}
 \Gamma(p/2)\E R_k^p=
 \sum_{\pi:\,l\le k} k^{\underline l}
 \int_0^\infty(1-h)^{k-l}
       \prod_{A\in\pi}g_{|A|}\dd\log s\,.
\end{equation*}
Here $k^{\underline l}=k(k-1)\cdots(k-l+1)$. Absolute integration for
fixed $k$ follows from $\sum |Y_i|\le C\sqrt{k\sum Q_i}$.
For $k\ge2p$ we have $(1-h)^{k-l}\le e^{-kh/2}$. Bound all but one kernel by multiples of $h$, absorb $(kh)^{l-1}$ into $e^{-kh/4}$, and apply~\eqref{eq:weight} to the remaining kernel with $c=1/4$ and $r=k$. This bounds every even moment uniformly in $k$.
\end{proof}

For a block of length $b$, Cauchy--Schwarz gives only $|Y|\le\sqrt b\sqrt Q$. We need a bound independent of $b$ on the part of the law relevant at large energies. We first let the number of blocks tend to infinity at fixed $b$, and only then let $b$ increase. Index the pair laws by $b\ge1$.
Each law has its own finite bound $|Y|\le C_b\sqrt Q$. Put
$F_b=\{|Y|>C_*\sqrt Q\}$ for a fixed constant $0<C_*<\infty$. Assume for
each fixed $b$ that
\begin{equation}\label{eq:smallbad}
 \E[(1-e^{-sQ})\1_{F_b}]=o(h_b(s))\quad (s\downarrow0)\,.
\end{equation}
Write $\gamma_j=\E G^j$ for $G\sim\N(0,1)$.
\begin{lemma}[Block converse]\label{lem:block}
Assume~\eqref{eq:smallbad} and
\begin{equation}\label{eq:allmoment}
 \sup_{b,k}\E |R_{b,k}|^j<\infty,\qquad
 \lim_{b\to\infty}\limsup_{k\to\infty}
 |\E R_{b,k}^j-\gamma_j|=0
 \quad(j=1,2,\ldots)\,.
\end{equation}
Then for each $\varepsilon>0$,
\begin{equation*}
 \lim_{b\to\infty}\limsup_{k\to\infty}
 \Pp\left(\max_{i\le k}Q_{b,i}>\varepsilon\sum_{i=1}^k Q_{b,i}\right)=0\,.
\end{equation*}
\end{lemma}

For one fixed law we may repeat it for every $b$. The proof first identifies the exponentially weighted moments of a block by induction on the moment order. A sufficiently high even moment then detects any block that carries a positive fraction of the energy.

\begin{proof}
\emph{Comparison and bounds.}
Omit the subscript $b$. Compare $Y$ with $Y^*=\sqrt Q\,G$ with
$G$ independent of $Q$. Its kernels are
$g_j^*(s)=\gamma_j\E[(sQ)^{j/2}e^{-sQ}]$, with odd kernels zero.
Write $\Delta_j=g_j-g_j^*$. For either set of kernels
\eqref{eq:primitive} holds with constants independent of $b$ for
$0<T\le T_b$, with the cutoff allowed to depend on $b,j$.
Indeed, for $j\ge2$ split into $F_b$ and its complement. In the
pointwise bound and its integral, the bad part costs at most
\begin{equation*}
 C_{b,j}\E[(1-e^{-TQ})\1_{F_b}]=o_b(h(T))\,,
\end{equation*}
since $z^{j/2}e^{-z}$ and its integral from $0$ to $z$ against
$\dd\log z$ are bounded by constants times $1-e^{-z}$.
Here and below $o_b$ denotes a limit at fixed $b$. On the complement use $C_*$.
For $g_1$, the tilted mean in Lemma~\ref{lem:tilt} is bounded
uniformly by Cauchy--Schwarz applied to $R_k\sqrt{s\sum Q_i}$
using~\eqref{eq:allmoment}. The derivative argument then works with the
same split, since $|\sqrt sY\,sQ|\le C_b(sQ)^{3/2}$.
On the full half-line~\eqref{eq:primitive} holds with constants
depending on $b,j$. Thus~\eqref{eq:weight} is uniform in the iterated
limit, since the contribution from $s>T_b$ is exponentially small as
$r\to\infty$ for fixed $b$. These observations also apply to $\Delta_j$.

\emph{Poissonization.}
For an independent Poisson count $N_r$ of mean $r$, the same gamma
calculation and the factorial moments give, for every integer $p\ge1$,
\begin{equation}\label{eq:pois}
 \Gamma(p/2)\E R_{N_r}^p
   =\sum_{\pi} r^{|\pi|}
     \int_0^\infty e^{-rh(s)}
     \prod_{A\in\pi}g_{|A|}(s)\dd\log s\,.
\end{equation}
For absolute integrability, the sum of the absolute rewards divided by the square root of the total energy is at most $C_b\sqrt{N_r}$ for the original law and $(\sum_{i\le N_r}G_i^2)^{1/2}$ for the comparison law. Both bounds have finite moments of every order. The comparison moment is $\gamma_p(1-e^{-r\Pp(Q>0)})$. Since $N_r\to\infty$ in probability,~\eqref{eq:allmoment} makes the difference of the two moments tend to zero as $r\to\infty$ followed by $b\to\infty$, in the sense of the iterated limsup in~\eqref{eq:allmoment}.

We prove inductively that
\begin{align}
 &\lim_{b\to\infty}\limsup_{r\to\infty}
 \left|r\int_0^\infty e^{-rh}\Delta_p\dd\log s\right|=0\,,\label{eq:oneblock}\\
 &\lim_{b\to\infty}\limsup_{s\downarrow0}|\Delta_p(s)|/h(s)=0\,.
 \label{eq:kernel}
\end{align}
For $p=1$,~\eqref{eq:oneblock} is immediate. At a later step subtract
the formulas~\eqref{eq:pois}. In any partition with at least two parts,
telescope the product difference. It has a factor $\Delta_j$, $j<p$.
On an interval $(0,T_b]$ sufficiently small for that $b$, this factor is at most
$\varepsilon h$ in absolute value for every sufficiently large $b$,
by~\eqref{eq:kernel} at lower orders. Leave a different kernel in
\eqref{eq:weight} and absorb the remaining powers of $rh$ in the
exponential. The cost is at most $C_p\varepsilon$ in the iterated limit.
Away from zero the cost tends to zero for each $b$. This proves
\eqref{eq:oneblock}.

\emph{Recovering the local estimate.}
For any continuous compactly supported $\psi$ on $(0,\infty)$,
\eqref{eq:oneblock} implies
\begin{equation}\label{eq:bump}
 \lim_{b\to\infty}\limsup_{r\to\infty}
 \left|r\int_0^\infty\psi(rh(s))\Delta_p(s)\dd\log s\right|=0\,.
\end{equation}
Approximate $e^u\psi(u)$ uniformly on $[0,\infty]$ by polynomials in $e^{-u}$. After multiplication by $e^{-u}$ each monomial is covered by~\eqref{eq:oneblock} with $r$ replaced by a positive integer multiple of $r$. Estimate~\eqref{eq:weight} controls the error. This proves the
claim without any lower bound on the logarithmic derivative of $h$.

To control cancellation in~\eqref{eq:bump}, differentiate the kernel difference to obtain
\begin{equation*}
 s\Delta_p'(s)=\tfrac p2 \Delta_p(s)-J_p(s),\qquad
 J_p(s)=\E[((\sqrt sY)^p-\gamma_p(sQ)^{p/2})\,sQ e^{-sQ}]\,.
\end{equation*}
For any $\eta>0$ there is $K_\eta$ independent of $b$ such that for
$0<a<t$ sufficiently small (depending on $b$),
\begin{equation}\label{eq:persist}
 \int_a^t|J_p(s)|\dd\log s
 \le K_\eta(h(t)-h(a))+\eta h(t)\,.
\end{equation}
Indeed the bad part is $o_b(h(t))$ by~\eqref{eq:smallbad}.
For the rest use $z^{1+p/2}e^{-z}\le K z e^{-z}+\delta z e^{-z/2}$,
first choosing $\delta$ small and then $K$ large. Integration proves
\eqref{eq:persist}.

If~\eqref{eq:kernel} fails, for arbitrarily large $b$ there are
arbitrarily small $a$ with $|\Delta_p(a)|\ge c h(a)$ for a fixed $c>0$.
Take $r=1/h(a)$. Choose $\eta$ small and then $\delta>0$ small in
\eqref{eq:persist}. Throughout $1\le rh(t)\le1+\delta$,
\begin{equation*}
 \Delta_p(t)=(t/a)^{p/2}
   \left[\Delta_p(a)-\int_a^t(a/s)^{p/2}J_p(s)\dd\log s\right]
\end{equation*}
has constant sign and $r|\Delta_p(t)|\ge c/2$. The full interval in
$rh(t)$ is reached for sufficiently small $a$, with the largest $t$
tending to zero for fixed $b$. The choices of $\eta$ and $\delta$ are independent of $b$. For a continuous nonnegative nonzero $\psi$ supported in $(1,1+\delta)$ we have
\begin{equation*}
 \left|r\int_0^\infty \psi(rh(t))\Delta_p(t)\dd\log t\right|
 \ge \frac c2\int_1^{1+\delta}\psi(u)\,\frac{\mathrm du}{u}>0\,,
\end{equation*}
because $\mathrm d\log h(t)/\mathrm d\log t\le1$. Taking $a\downarrow0$ at each such $b$ contradicts~\eqref{eq:bump} and closes the induction.

\emph{Excluding a dominant block.}
Choose $k_0\ge2$ with $\gamma_{2k_0}> C_*^{2k_0}$. Then, with $z=sQ$,
\begin{equation*}
 \Delta_{2k_0}(s)\le
 -c\,\E[z^{k_0}e^{-z}]
 +C_{b,k_0}\E[z^{k_0}e^{-z}\1_{F_b}],\qquad c>0\,.
\end{equation*}
The positive error integrated against $r e^{-rh(s)}\dd\log s$
tends to zero for fixed $b$, by the primitive estimate
$o_b(h(T))$ and the unit-interval argument of~\eqref{eq:weight}.
Thus~\eqref{eq:oneblock} makes the integral of the first expectation
vanish in the iterated limit. By the gamma integral and conditioning on $N_r$, the integral equals
\begin{equation*}
 \Gamma(k_0)\,\E\sum_{i\le N_r}
 \left(\frac{Q_i}{\sum_{j\le N_r}Q_j}\right)^{k_0}\,.
\end{equation*}
The $k_0$th power of the largest share is at most the sum of these powers. Thus the largest share tends to zero in probability and in mean in the iterated limit. To return to deterministic $k$, take $r=k$. Conditional on $N_k=l$,
the expected fraction of energy lost by retaining only the first
$\min(k,l)$ among $\max(k,l)$ observations is at most
$|k-l|/\max(k,l)$ by exchangeability. Indeed, after padding the shorter vector of shares with zeros, the $\ell^1$ distance between the two vectors is at most twice the lost fraction, including the zero convention. This also bounds the change of the largest share.
Since $N_k/k\pto1$, the claimed conclusion follows.
\end{proof}

\section{The finite-range converse}\label{sec:finite}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Finite dependence implies $\rho(j)=0$ for $j>m$, so Theorem~\ref{thm:mix} applies. For a centered integrable marginal,
\begin{equation*}
 K(x)=1-\frac{(\E U_0(x))^2}{L(x)}
       +\frac{2}{L(x)}\sum_{j=1}^m\Cov(U_0(x),U_j(x))\,.
\end{equation*}
The middle term tends to zero. Consequently $K(x)\to1$ is equivalent to~\eqref{eq:main-cov}. It remains to prove that $T_n\law\N(0,1)$ forces $M_n/V_n\pto0$. With finite second moment the maximum
claim follows from the ergodic theorem and a union bound. Suppose
$\E X_0^2=\infty$.

\emph{Uniform moments for subsamples.}
Write $h_0(s)=\E(1-e^{-sX_0^2})$. Tightness of $T_n$ implies
\begin{equation}\label{eq:truncmean}
 \sqrt s\,|\E U_0(s^{-1/2})|\le C h_0(s)\,.
\end{equation}
Indeed, let $n=\lfloor c/h_0(s)\rfloor$ with fixed sufficiently small
$c>0$. The probability of any truncation is at most $c/(1-e^{-1})$.
The expected truncated energy in units of $s^{-1}$ is bounded, and the
variance of the truncated sum in units of $s^{-1/2}$ is bounded by
$(2m+1)nsL(s^{-1/2})=O(1)$, since $sL(s^{-1/2})\le h_0(s)/(1-e^{-1})$. If its mean in these units were unbounded
along a sequence, Chebyshev's and Markov's inequalities would contradict
tightness on an event of probability bounded below on which there is no
truncation and the normalized energy is bounded. This proves
\eqref{eq:truncmean}. For the corresponding i.i.d.\ tightness criterion see Griffin~\cite{Griffin}.
The bound $|z(e^{-z^2}-\1_{\{|z|\le1\}})|\le C(1-e^{-z^2})$
transfers~\eqref{eq:truncmean} to the kernel $g_1$ for $(X_0,X_0^2)$.

In any finite deterministic set $I$ split the observations into
$m+1$ residue classes modulo $m+1$. Each class is i.i.d. With $S_I$ and
$V_I^2$ the sum and energy on $I$, $|S_I|/V_I$ is bounded by the sum
of the absolute values of the class ratios. Lemma~\ref{lem:tilt} gives
\begin{equation}\label{eq:subset}
 \sup_I \E |S_I/V_I|^p<\infty\qquad (0<p<\infty)\,.
\end{equation}
In particular the moments of $T_n$ converge to the Gaussian moments.
Exchangeability within the class of $i$ also gives
$\E[X_i^2/V_n^2]\le1/\lfloor n/(m+1)\rfloor$ for $n\ge m+1$,
by replacing the denominator with the energy of that class.

\emph{Deleting gaps.}
For each fixed $b$ retain consecutive blocks of length $b$ separated
by gaps of $m$ observations, starting at the first observation. Use
$k=\lfloor n/(b+m)\rfloor$ complete periods, with kept indices $I$
and all remaining indices $J$. The block pairs
\begin{equation*}
 (Y,Q)=\left(\sum_{i=1}^b X_i,\ \sum_{i=1}^b X_i^2\right)
\end{equation*}
are i.i.d.\ across the retained blocks. We have
$\limsup_n \E[V_J^2/V_n^2]\le(m+1)m/(b+m)$.
Moreover
\begin{equation*}
 |T_n-S_I/V_I|
 \le |S_J/V_J|(V_J/V_n)
   +|S_I/V_I|\,(1-V_I/V_n)
\end{equation*}
on $V_n>0$, and the left side is zero otherwise.
Since $1-V_I/V_n\le V_J^2/V_n^2$ on positive energy,~\eqref{eq:subset} and H\"older's inequality imply that the difference goes
to zero in every fixed $L^p$, $p\ge1$, in the iterated limit
$n\to\infty$ followed by $b\to\infty$. Taking $n=k(b+m)$ proves
\eqref{eq:allmoment}.

\emph{Large blocks in the tail.}
Always $|Y|\le\sqrt b\sqrt Q$. We verify~\eqref{eq:smallbad} with
$C_*=\sqrt{m+1}+1$. If all indices satisfying
$|X_i|>\sqrt Q/b$ lie within a span of $m$ steps, the sum of their absolute values is at most $\sqrt{m+1}\sqrt Q$ and the sum of the remaining absolute values
is at most $\sqrt Q$. Otherwise one can choose two such indices
$i,j$ with $|i-j|>m$. On this event $Q\le b^2 X_i^2$, and when
$Q>A^2$ we also have $|X_j|>A/b$. Thus
\begin{equation*}
 \E[(1-e^{-sQ})\1_{F_b}]
 \le sA^2+b^2 h_0(b^2s)\,\Pp(|X_0|>A/b)\,.
\end{equation*}
Here only the two separated observations had to be independent.
Since $h_b(s)\ge h_0(s)$, $h_0(b^2s)\le b^2h_0(s)$, and
$h_0(s)/s\to\infty$, send $s\downarrow0$ first and then $A\to\infty$
for each fixed $b$. This proves~\eqref{eq:smallbad}.
Lemma~\ref{lem:block} now makes the largest kept energy share
negligible in the iterated limit. The full maximum share is at most
that share plus $V_J^2/V_n^2$. The full share $M_n^2/V_n^2$ does not depend on $b$. Taking the limsup in $n$ and then letting $b\to\infty$ proves the assertion.
\end{proof}

For a single block law we can identify the required truncation directly in terms of its energy. This version will apply to complete regenerative cycles.

\begin{corollary}[Fixed reward and energy]\label{cor:pair}
Let $(Y_i,Q_i)$ be i.i.d.\ copies of $(Y,Q)$ with
$Q\ge0$, $\Pp(Q>0)>0$ and $|Y|\le C\sqrt Q$ for a finite $C>0$. Write
$H_Q(x)=\E[Q\1_{\{Q\le x\}}]$.
Then $R_k\law\N(0,1)$ if and only if
\begin{equation}\label{eq:pair}
 \E Y=0,\quad H_Q\text{ slowly varying},\qquad
 \E[Y^2\1_{\{Q\le x\}}]/H_Q(x)\longrightarrow1\,.
\end{equation}
Here $\E Y=0$ includes integrability.
\end{corollary}
\begin{proof}
Tightness implies uniform moments by Lemma~\ref{lem:tilt}.
Under the scalar limit, Lemma~\ref{lem:block} with $C_*=C$ forces
$\max_{i\le k}Q_i/\sum_{i\le k}Q_i\pto0$.
If $x\Pp(Q>x)\ge c H_Q(x)$ along $x\to\infty$, take
$k=\lfloor1/\Pp(Q>x)\rfloor$. Exactly one exceedance occurs with
probability tending to $e^{-1}$. Given this event the expected remaining
sum is at most $2x/c$. With conditional probability at least $1/2$ that sum is at most $4x/c$, leaving a share of at least $c/(c+4)$ for the largest observation. This contradicts negligibility. Hence
$x\Pp(Q>x)=o(H_Q(x))$, which implies slow variation.

For slowly varying $H_Q$, take $a_k\to\infty$ with $a_k\sim kH_Q(a_k)$ and
$a_{k+1}/a_k\to1$. The truncated-moment calculation of
Section~\ref{sec:mix}, applied to $\sqrt Q$, gives
$\sum_{i\le k}Q_i/a_k\pto1$, finite $\E\sqrt Q$, and
$k\E[\sqrt Q\1_{\{Q>a_k\}}]=o(\sqrt{a_k})$.
Since $|Y|\le C\sqrt Q$ and $\sqrt{a_k}=o(k)$, tightness forces $\E Y=0$ by the law of large numbers.
Truncate $Y$ at $Q\le a_k$ and center. The mean correction is
$o(\sqrt{a_k})$ for the whole sum, and the Lindeberg condition follows
by bounding the truncated second moment above
$|Y|>\varepsilon\sqrt{a_k}$ by
$C^2[H_Q(a_k)-H_Q(\min(1,\varepsilon^2/C^2)a_k)]$.
Thus every subsequential limit of the variance ratio in
\eqref{eq:pair} along $a_k$ gives a centered Gaussian limit with that
variance, including zero. The ratio is bounded, so normality forces convergence to one along $a_k$. Bracketing $x$ at its first upcrossing by $a_k$ extends this convergence to all $x$ by monotonicity of the numerator and slow variation of the denominator.
\end{proof}

\section{Regenerative sequences}\label{sec:regen}

Recall the cycle $(X_1,\ldots,X_L)$ of Section~\ref{sec:results}, its reward $Y$, its energy $Z$ and its standardized reward $D$. We write $L$ for the length of a cycle and $L(x)$ for the truncated marginal second moment of a stationary sequence. Index independent cycles by $j$ and put
\begin{align*}
 \tau_k&=\sum_{j=1}^k L_j, & N(n)&=\max\{k:\tau_k\le n\},\\
 U_k&=\sum_{j=1}^kY_j, & C_k&=\sum_{j=1}^k Z_j\,.
\end{align*}
Empty sums are zero. The number $N(n)$ of complete cycles depends on their lengths and hence possibly on their rewards. Conditioning on this count can change the joint law of the summands. We will control all indices near $n/\mu$ at once, where $\mu=\E L$.

\subsection{Changing the number of cycles}

\begin{lemma}[Random indices]\label{lem:transfer}
Let $(Y_j,Z_j)$ be i.i.d.\ pairs with $Z\ge0$, $\Pp(Z>0)>0$ and $Y=0$ on $\{Z=0\}$. Suppose
\begin{equation}\label{eq:multiplier}
 \sup_{q\ge1}\E\frac{\sum_{i=1}^qY_i^2}{C_q}<\infty\,.
\end{equation}
Write $R_k=U_k/\sqrt{C_k}$. Let $m\to\infty$ be deterministic and $K$ a nonnegative integer-valued random index with $K/m\pto1$. If either $R_K$ or $R_m$ is tight, then $R_K-R_m\pto0$.
\end{lemma}

\begin{proof}
Fix $0<\delta<1/4$, set $p=\lfloor(1-\delta)m\rfloor$, $q=\lceil(1+\delta)m\rceil$ and condition on the unordered sample of the first $q$ pairs. In their original order they form a uniform permutation of this sample. Write $\E_*$ for the conditional expectation. On $C_q>0$,
\begin{align}
 \E_*\frac{C_q-C_p}{C_q}&=\frac{q-p}{q}\,,\label{eq:lost}\\
 \E_*\max_{p\le k\le q}\frac{|U_k-(k/q)U_q|^2}{C_q}
 &\le C\,\frac{q-p}{q}\,\frac{\sum_{i=1}^qY_i^2}{C_q}\,.\label{eq:bridge}
\end{align}
For the second estimate, expose the centered rewards $Y_i-U_q/q$ in reverse order. If $B_j$ is the sum of the first $j$ draws, then $B_j/(q-j)$ is a martingale for $j<q$. The sampling variance at $d=q-p$ is
\begin{equation*}
 \E_*B_d^2=\frac{d(q-d)}{q(q-1)}\sum_{i=1}^q(Y_i-U_q/q)^2\,.
\end{equation*}
Doob's inequality yields~\eqref{eq:bridge}, since $q-d=p$ is comparable to $q$.

For $p\le k\le q$ we have
\begin{equation*}
 R_k\sqrt{C_k/C_q}=\frac{k}{q}R_q+\frac{U_k-(k/q)U_q}{\sqrt{C_q}}\,.
\end{equation*}
The event $\{p\le K\le q,\ C_p>0\}$ has probability tending to one for fixed $\delta$. By~\eqref{eq:multiplier}--\eqref{eq:bridge}, the maximum absolute error on the right tends to zero in probability as $m\to\infty$ and then $\delta\downarrow0$. In the same limits the factors on both sides tend uniformly to one. Applying the identity at the tight index first gives tightness of $R_q$ in these limits, then $\max_{p\le k\le q}|R_k-R_q|\pto0$ in the same sense. The asserted difference does not depend on $\delta$.
\end{proof}

For the concatenated sequence the unfinished cycle is tight at any deterministic horizon, uniformly in that horizon. Indeed, for any almost surely finite nonnegative cycle statistic $F$,
\begin{equation*}
 \Pp(F_{N(n)+1}>x)
 =\sum_{s=0}^n\sum_{j\ge0}\Pp(\tau_j=n-s)\Pp(L>s,F>x)
 \le \E[L\1_{\{F>x\}}]\,.
\end{equation*}
The renewal mass at each integer is at most one, and the bound tends to zero by integrability of $L$. Apply this estimate to $Z$ and to
\begin{equation*}
 M^{\rm cyc}=\max_{1\le k\le L}\left|\sum_{i=1}^k X_i\right|\,.
\end{equation*}
For $K=N(n)$ and $m=\lfloor n/\mu\rfloor$ we have $K/m\to1$ and $C_K\to\infty$ almost surely. Thus $V_n^2/C_K\pto1$ and $(S_n-U_K)/\sqrt{C_K}\pto0$. Whenever~\eqref{eq:multiplier} holds, Lemma~\ref{lem:transfer} yields, for any probability law $\Lambda$,
\begin{equation}\label{eq:transfer}
 S_n/V_n\law\Lambda
 \quad\Longleftrightarrow\quad U_m/\sqrt{C_m}\law\Lambda\,.
\end{equation}
Indeed, convergence on either side supplies the required tightness, and $m$ visits every integer since $\mu\ge1$.

\subsection{A criterion in terms of one cycle}\label{sec:marks}

The integral $I_p$ in~\eqref{eq:marktest} arises by integrating the difference between the reward kernel and its Gaussian counterpart over the scale parameter. This integration matters when $h$ grows very slowly near zero.

\begin{proof}[Proof of Theorem~\ref{thm:cycle}]
By conditioning on $Z_1,\ldots,Z_q$ in~\eqref{eq:multiplier}, the expectation there is bounded by $C_2$ from~\eqref{eq:markhyp}. By~\eqref{eq:transfer} it suffices to prove the assertion for i.i.d.\ pairs. Use the notation of Section~\ref{sec:mellin} with $Q=Z$ and write
\begin{equation*}
 \Delta_p(s)=\E[(D^p-\gamma_p)(sZ)^{p/2}e^{-sZ}],\qquad
 F_p(s)=\int_0^s\Delta_p(t)\dd\log t\,.
\end{equation*}
Fubini's theorem gives $F_p(s)=\E[(D^p-\gamma_p)I_p(sZ)]$, since $I_p$ is bounded and $\E|D|^p<\infty$.

\emph{Necessity.} Assume $U_m/\sqrt{C_m}\law\N(0,1)$. The proof of Lemma~\ref{lem:tilt} extends to the present setting. For the tilted variance use $\E[Y^2\mid Z]\le C_2 Z$. All absolute
kernel estimates at orders at least two, and the derivative estimate
for $g_1$, follow by conditioning on $Z$. For fixed $k$, the bound
$\sum|Y_i|/\sqrt{\sum Z_i}\le(\sum D_i^2)^{1/2}$, with $D_i$ here
denoting the individual marks, justifies absolute integration.
The same bound has finite moments for a Poisson count. Thus the deterministic-count ratios have uniformly bounded absolute moments of each order, and their moments converge to the Gaussian moments. The induction through~\eqref{eq:kernel} in Lemma~\ref{lem:block} applies to this fixed law. In the bound for $J_p$ we first condition on $Z$, replacing $C_*^p$ by $C_p$ with no exceptional set. Only the final exclusion of a dominant block in Lemma~\ref{lem:block} requires a common bound $C_*$ at all orders. In particular
\begin{equation*}
 \Delta_p(s)=o(h(s)),\qquad
 r\int\psi(rh(t))\Delta_p(t)\dd\log t\longrightarrow0
\end{equation*}
for compactly supported continuous tests on $(0,\infty)$.

To recover $F_p$, take $r=1/h(s)$. The mass in absolute value of
$r\Delta_p(t)\dd\log t$ on $rh(t)\le\varepsilon$ is $O(\varepsilon)$ by
\eqref{eq:primitive}. On $1-\delta\le rh(t)\le1+\delta$ the mass
in absolute value is at most
\begin{equation*}
 o(1)+\frac2p\{2K_\eta\delta+\eta(1+\delta)\}\,.
\end{equation*}
Indeed integrate $(p/2)|\Delta_p|\le t(|\Delta_p|)' + |J_p|$ almost everywhere
against $\dd\log t$, using~\eqref{eq:persist} and the endpoint bound
$\Delta_p=o(h)$. Choose $\eta$ small first and then $\delta$ small.
The bound is therefore arbitrarily small in the limit. Continuous cutoffs of $\1_{(0,1]}$ now yield $F_p(s)/h(s)\to0$.

\emph{Sufficiency.} Suppose~\eqref{eq:marktest}. Integrating the derivative
identity gives $\Delta_p(s)=pF_p(s)/2-\int_0^s J_p(t)\dd\log t$.
The last integral is $O(h(s))$ by the exponential bound for
$z^{1+p/2}e^{-z}$ and~\eqref{eq:markhyp}. In particular
$|g_1|=O(h)$, so Lemma~\ref{lem:tilt} gives uniform moments.
We also have $|s\Delta_p'(s)|=O(h(s))$ by the same identity before
integration. For fixed $0<\delta<1$ average $\Delta_p$ on $[s,e^\delta s]$
against $\dd\log t/\delta$. The average is $o(h(s))$ since
$h(e^\delta s)\le e^\delta h(s)$, while its difference from $\Delta_p(s)$
is $O(\delta h(s))$. Hence $\Delta_p=o(h)$. Integration by parts gives
\begin{equation*}
 r\int_0^\infty e^{-rh}\Delta_p\dd\log s
 =r e^{-rh(\infty)} F_p(\infty)
   +r^2\int_0^\infty e^{-rh(s)} F_p(s)h'(s)\dd s\longrightarrow0
\end{equation*}
by boundedness of $F_p$ and $F_p=o(h)$ at zero. Apply the product
comparison in~\eqref{eq:pois}. The one-part term vanishes by this
display and all other differences by $\Delta_p=o(h)$ and~\eqref{eq:weight}.
All Poissonized moments therefore converge to the Gaussian moments.
Moment determinacy gives convergence in law. For an independent Poisson count $N_m$ of mean $m$, $N_m/m\pto1$. Lemma~\ref{lem:transfer} with $K=N_m$ therefore gives the same limit for deterministic $m$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:dichotomy}]
For a cycle, $D^2\le L$ by Cauchy--Schwarz, so $\E D^2<\infty$. Independence of $D$ and $Z$ gives~\eqref{eq:multiplier} with expectation $\E D^2$. By~\eqref{eq:transfer} we may study
\begin{equation*}
 R_m=\sum_{i=1}^m a_{mi}D_i,\qquad a_{mi}=\sqrt{Z_i/C_m},\qquad
 a_m^*=\max_{1\le i\le m}a_{mi}\,.
\end{equation*}

If $H_Z$ is slowly varying, then $a_m^*\pto0$ by the truncation estimates of Section~\ref{sec:mix} applied to $\sqrt Z$. Conditional on the energies, the centered sum has variance $\Var D$. Since $\sum_i a_{mi}\ge1/a_m^*$, tightness requires $\E D=0$. For centered $D$ with characteristic function $\phi$, the expansion $\log\phi(u)=-u^2\E D^2/2+o(u^2)$ at zero and $\sum_i a_{mi}^2=1$ give
\begin{equation*}
 \prod_{i=1}^m\phi(t a_{mi})\pto \exp(-t^2\E D^2/2)\,.
\end{equation*}
Taking expectations proves the first assertion.

If $H_Z$ is not slowly varying, there are $c,\delta>0$ and a subsequence on which $\Pp(a_m^*\ge c)\ge\delta$, by the single-exceedance argument in Corollary~\ref{cor:pair}. Suppose $R_m\law G$. Choose the first maximizing index using only the energies and replace its mark by an independent copy $D'$. The resulting sum $R'_m$ has the same law as $R_m$. For every $x>0$, along the subsequence,
\begin{equation*}
 \delta\,\Pp(c|D-D'|>2x)
 \le \Pp(|R_m-R'_m|>2x)
 \le 2\Pp(|R_m|>x)\longrightarrow 2\Pp(|G|>x)\,.
\end{equation*}
Hence $D-D'$ has all absolute moments. Conditional Jensen gives $\E|D-\E D|^p\le\E|D-D'|^p$ for every integer $p\ge1$, so independence now implies~\eqref{eq:markhyp}.

The test in~\eqref{eq:marktest} factors as $(\E D^p-\gamma_p)\E I_p(sZ)$. Along a sequence $x\to\infty$ we have $x\Pp(Z>x)\ge c_1 H_Z(x)$ for some $c_1>0$, since $x\Pp(Z>x)=o(H_Z(x))$ would imply slow variation. Along this sequence,
\begin{equation*}
 \E I_p(Z/x)\ge I_p(1)\Pp(Z>x),\qquad
 h(1/x)\le H_Z(x)/x+\Pp(Z>x)\,.
\end{equation*}
All moments of $D$ must therefore be Gaussian, which determines its law. Conversely, if $D$ is standard normal, so is $R_m$ conditional on the energies for every $m$.
\end{proof}

\subsection{Cycle sums and within-cycle fluctuations}

At an endpoint the unfinished cycle contributes a tight error. For a path we must control excursions throughout the observation interval, including those in the complete cycles. We compare $V_n$ with the divisor formed from the complete rewards,
\begin{equation*}
 J_k^2=\sum_{j=1}^kY_j^2,\qquad A_n=J_{N(n)}\,.
\end{equation*}
Here $J_k$ is the nonnegative square root, and $A_n$ is set to one when it vanishes. This divisor requires observed or recoverable regeneration times. In this subsection assume $\Pp(Y\ne0)>0$.
Write (D) for the centered normal domain condition
\begin{equation*}
 \E|Y|<\infty,\qquad \E Y=0,\qquad
 H(x)=\E[Y^2\1_{\{|Y|\le x\}}]\ \text{slowly varying at infinity}\,.
\end{equation*}
Under (D), take $b_m$ regularly varying of index $1/2$ with
$mH(b_m)/b_m^2\to1$. Theorem~\ref{thm:main} with dependence range zero gives the classical i.i.d.\ characterization~\cite{GGM,CSW}. In particular, $U_m/J_m\law\N(0,1)$ characterizes (D), and under (D) the estimates of Section~\ref{sec:mix} give
\begin{equation*}
 J_m/b_m\pto1,\qquad m\Pp(|Y|>\varepsilon b_m)\to0,\qquad
 (U_{\lfloor mt\rfloor}/b_m)_t\law B
\end{equation*}
on every compact time interval. For the passage from cycles to calendar
time the extra path condition is the analogue of the within-cycle
maximum criterion of Glynn and Whitt~\cite[Theorem~1 and Table~1]{GW} for the finite-variance case.

\Needspace{9\baselineskip}
\begin{theorem}[Regenerative normalizations]\label{thm:regen}
The following assertions hold.
\begin{enumerate}
\item $S_n/A_n\law\N(0,1)$ if and only if (D) holds.
\item There is a positive random scalar $A'_n$ such that
$(S_{\lfloor nt\rfloor}/A'_n)_{0\le t\le1}\law B$ in $J_1$
if and only if (D) holds and
\begin{equation}\label{eq:regenM}
 m\Pp(M^{\rm cyc}>\varepsilon b_m)\longrightarrow0
 \qquad(\varepsilon>0)\,.
\end{equation}
In this case $A_n$ works and every such $A'_n$ satisfies $A'_n/A_n\pto1$.
\item Under (D), $S_n/V_n\law\N(0,1)$ if and only if
\begin{equation}\label{eq:regenZ}
 m\Pp(Z>\varepsilon b_m^2)\to0\quad(\varepsilon>0),\qquad
 \frac{m}{b_m^2}\E[Z\1_{\{Z\le b_m^2\}}]\to1\,.
\end{equation}
Without assuming (D) in advance, the Brownian limit with $V_n$
is equivalent to (D),~\eqref{eq:regenM} and~\eqref{eq:regenZ} together.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Endpoint with the cycle divisor.} Set $K=N(n)$ and $m=\lfloor n/\mu\rfloor$. Apply Lemma~\ref{lem:transfer} with $Y^2$ in place of $Z$. The expectation in~\eqref{eq:multiplier} is at most one. Since $J_K\to\infty$ almost surely, the unfinished reward divided by $A_n$ tends to zero in probability. Thus $S_n/A_n$ and $U_m/J_m$ have the same limit whenever one converges, proving part~1.

\emph{Functional criterion.}
Under (D), the functional i.i.d.\ limit and the renewal law of large
numbers give $U_{N(\lfloor nt\rfloor)}/b_m\law B(t)$ as processes,
since the time changes converge uniformly to the identity.
Monotonicity of $J_k$ and regular variation give $A_n/b_m\pto1$ by
bounding $K$ between $p=\lfloor(1-\delta)m\rfloor$ and $q=\lceil(1+\delta)m\rceil$ with high probability, then letting $\delta\downarrow0$. Condition~\eqref{eq:regenM}
makes $\max_{j\le 2m}M_j^{\rm cyc}/b_m\pto0$. Since $K+1\le 2m$ with probability tending to one, this proves sufficiency.

Conversely, suppose the functional limit holds for some $A'_n$.
Set $l=\lfloor n/(2\mu)\rfloor$. Uniformly in $t\in[0,1]$,
$\tau_{\lfloor lt\rfloor}/n\to t/2$ almost surely. Moreover
$\max_{j\le l}L_j/n\pto0$ by integrability. The continuous limit
therefore gives
\begin{equation*}
 (U_{\lfloor lt\rfloor}/A'_n)_t\law (B(t/2))_t,\qquad
 \max_{j\le l}M_j^{\rm cyc}/A'_n\pto0
\end{equation*}
by random time change and the uniform modulus of continuity in
probability. The event $\tau_l>n$ has vanishing probability.
Since $l$ visits every integer, the first convergence gives a standard Brownian normalization of the i.i.d.\ rewards on choosing one $n$ for each $l$ and using $A'_n/\sqrt2$ as divisor. The arbitrary-divisor assertion of Theorem~\ref{thm:mix} applied to the rewards gives (D). Consequently $U_l/b_l\law\N(0,1)$. The ratio $A'_n/b_l$ is tight, because $U_l/A'_n\law B(1/2)$ has a limit with no atom at zero. The second convergence above now gives $\max_{j\le l}M_j^{\rm cyc}/b_l\pto0$, equivalent to~\eqref{eq:regenM} by independence of the cycles. The uniqueness of the scale follows from the dyadic quadratic variation argument in Theorem~\ref{thm:angular} below.

\emph{Raw energy.}
Return to $m=\lfloor n/\mu\rfloor$.
The i.i.d.\ weak law $C_m/b_m^2\pto1$ is equivalent to
\eqref{eq:regenZ}. Sufficiency follows by truncating at $b_m^2$
and bounding the normalized variance by
$\varepsilon m\E[Z\1_{\{Z\le b_m^2\}}]/b_m^2+
m\Pp(Z>\varepsilon b_m^2)$ for $0<\varepsilon<1$.
For necessity let $f_m(z)=1-e^{-sz/b_m^2}$ with $s>0$.
Laplace transforms give $m\E f_m(Z)\to s$ and hence
$m\E[f_m(Z)^2]\to0$ by using $2s$ as well. At $s=1$ this controls
both $m\Pp(Z>\varepsilon b_m^2)$ and $m\E[(Z/b_m^2)^2\1_{\{Z\le b_m^2\}}]$, since $1-e^{-u}\ge(1-e^{-1})\min(u,1)$ for $u\ge0$. Taylor expansion of $f_m$ on $Z\le b_m^2$ then gives the truncated first moment in~\eqref{eq:regenZ}. Under these tests $V_n^2/b_m^2\pto1$ by the
same monotone sandwich and terminal tightness. This proves both
sufficiency statements.

Suppose now (D) and $S_n/V_n\law\N(0,1)$. Since also
$S_n/b_m\law\N(0,1)$ by part~1 and $A_n/b_m\pto1$, both $V_n/b_m$ and its reciprocal
are tight. Comparing $C_m$ to the energy at time $\lceil2\mu m\rceil$
shows that $C_m/b_m^2$ is tight, since $\Pp(\tau_m\le\lceil2\mu m\rceil)\to1$ and $b_{2m}/b_m\to\sqrt2$. Hence
$(1-\E f_m(Z))^m$ is bounded away from zero, so $m\E f_m(Z)=O(1)$.
Replacing $K$ by $m$ costs $o_{\Pp}(1)$ in normalized energy.
Indeed, on $p\le K\le q$ the difference is bounded by
$(C_q-C_p)/b_m^2$, whose Laplace transform differs from one
by at most $(q-p)\E f_m(Z)$. Let $\delta\downarrow0$ after $n\to\infty$.
The i.i.d.\ functional limit and continuity of $B$ give $(U_K-U_m)/b_m\pto0$.

Every subsequential joint limit of $(U_m/b_m,C_m/b_m^2)$ now has
the form $(G,T)$ with $G$ standard normal and $0<T<\infty$ a.s.
The two coordinates are independent, since for fixed $t\in\R$
\begin{equation*}
 m\E\big[|e^{itY/b_m}-1|f_m(Z)\big]
 \le |t|\varepsilon m\E f_m(Z)+2m\Pp(|Y|>\varepsilon b_m)\,.
\end{equation*}
The right side vanishes in the iterated limit, so the joint
Fourier--Laplace transform factors asymptotically by taking $m$th
powers (the product of the marginal one-step errors is $o(1/m)$).
Thus $G/\sqrt T$ is standard normal with $G$ independent of $T$.
It follows that $\E\exp(-s/T)=e^{-s}$ for $s>0$, and uniqueness of Laplace transforms forces $T=1$ almost surely.
This proves~\eqref{eq:regenZ}. Finally, a functional limit with
$V_n$ already implies (D) and~\eqref{eq:regenM} by part~2, so
the scalar necessity applies.
\end{proof}

When the standardized reward is bounded, a Gaussian endpoint already forces the normal domain condition on the reward.

\begin{corollary}[Bounded standardized rewards]\label{cor:regenbound}
If $|Y|\le C\sqrt Z$ almost surely, then $S_n/V_n\law\N(0,1)$
if and only if (D) and~\eqref{eq:regenZ} hold, with neither assumed
in advance. For bounded cycle length the scalar and functional raw
limits are equivalent.
\end{corollary}
\begin{proof}
Suppose $S_n/V_n\law\N(0,1)$. Condition~\eqref{eq:multiplier} holds with bound $C^2$, so~\eqref{eq:transfer} gives $U_m/\sqrt{C_m}\law\N(0,1)$.
By Corollary~\ref{cor:pair}, $\E Y=0$, $H_Z$ is slowly varying and
$\E[Y^2\1_{\{Z\le x\}}]\sim H_Z(x)$. With $C\ge1$,
\begin{equation*}
 \E[Y^2\1_{\{Z\le x/C^2\}}]\le H(\sqrt x)
 \le \E[Y^2\1_{\{Z\le x\}}]+x\Pp(Z>x)\,.
\end{equation*}
Thus $H(\sqrt x)\sim H_Z(x)$ and (D) follows. Apply
Theorem~\ref{thm:regen}. If $L$ is bounded, $(M^{\rm cyc})^2\le LZ$ gives
\eqref{eq:regenM} from~\eqref{eq:regenZ}.
\end{proof}

\section{A Gaussian endpoint without a Brownian limit}\label{sec:counter}

The second case of Corollary~\ref{cor:dichotomy} suggests a construction. We prescribe an independent Gaussian standardized reward and a heavy-tailed cycle energy. We prove fast mixing by showing that the probability of ending a run stays bounded away from zero even after its amplitude and its current age have been observed.

\begin{proof}[Proof of Theorem~\ref{thm:counter}]
\emph{A Gaussian reward conditional on the energy.}
Independently sample $G\sim\N(0,1)$ and $H>0$ with density
$f(h)=\alpha(1+h)^{-1-\alpha}$. Here $H$ denotes an amplitude.
Write $r=|G|$, $j=\lceil r^2\rceil$, $\sigma=\operatorname{sign}(G)$,
ignoring the null event $G=0$. Choose $a=a_j(r)\in[-1,0]$ satisfying
\begin{equation*}
 \frac{j+a}{\sqrt{j+a^2}}=r\,.
\end{equation*}
The left side is strictly increasing there, with endpoints
$(j-1)/\sqrt{j+1}\le\sqrt{j-1}$ and $\sqrt j$.
Let $d_j(r)=\sqrt{j+a^2}$, $A=H/d_j(r)$.
A cycle consists of $j$ copies of $\sigma A$ followed by $\sigma Aa$.
Its length $j+1$ has an exponential tail. Its reward and energy are
\begin{equation*}
 Y=HG,\qquad Z=H^2\,.
\end{equation*}
At any positive deterministic cycle count $q$ the raw ratio $U_q/\sqrt{C_q}$
is exactly standard normal conditional on all the amplitudes $H_i$.
The cycle length depends on $G$, so this conditional statement cannot simply be applied at the renewal count. Instead, use~\eqref{eq:transfer}, whose moment bound~\eqref{eq:multiplier} holds with expectation one, to obtain the standard normal limit in calendar time.

The same limit holds in the stationary version. Choose the initial cycle according to its length-biased law and the initial position uniformly within that cycle, with fresh independent cycles on either side. Conditional on the initial residual segment, the remaining horizon differs from $n$ by a fixed finite amount. The residual reward and energy are finite almost surely and the energy of the fresh cycles tends to infinity. Slutsky's theorem followed by bounded convergence gives the endpoint limit.

\emph{A Markov representation.} During a run of equal observations the state records $(\sigma,A,i)$, with $i\ge1$ the current position. A separate state type records the single closing observation. The state of a run leaves its eventual length $j$ unobserved. For $x>0$ the weights for
$j=k$, given $A=x$ at the start of a run, are proportional to
\begin{equation*}
 w_k(x)=\int_{\sqrt{k-1}}^{\sqrt k}
     e^{-r^2/2}d_k(r) f(xd_k(r))\dd r\,.
\end{equation*}
The factor $d_k$ is the change of variable from $H$ to $A$.
At age $i$ keep only $k\ge i$. Thus the next state is a closing
state with probability $w_i(x)/\sum_{k\ge i}w_k(x)$, drawing $r$
with the normalized integrand at $k=i$ and emitting $\sigma x a_i(r)$.
Otherwise continue to age $i+1$. After a closing state draw a fresh
initial state from its law $\lambda$. This produces precisely the
cycles above by successive conditioning.

Uniformly in $x>0$ and $k\ge1$,
\begin{equation*}
 w_k(x)\asymp e^{-k/2}(1+x\sqrt k)^{-1-\alpha}\,.
\end{equation*}
Indeed $d_k\in[\sqrt k,\sqrt{k+1}]$ and the integration interval
has length comparable to $k^{-1/2}$. The tail sum from $i$ is at
most a constant times $w_i$ and $w_{i+1}\ge c_0 w_i$.
Both the continuation and the closing probabilities are therefore
bounded below. From a run state one can continue, close and reset.
From a closing state one can reset, close and reset.
For the transition kernel $P$ this proves
$P^3(x,\cdot)\ge\delta\lambda(\cdot)$ for some $\delta>0$ and all
states $x$.

If $\Xi_i$ denotes the state at position $i$ of a fresh cycle, the stationary state law is
\begin{equation*}
 \pi(g)=\frac{\E\sum_{i=1}^{j+1}g(\Xi_i)}{\E(j+1)}
\end{equation*}
for bounded measurable $g$. Indeed, conditional on a run having reached age $i$, the transition above uses precisely the conditional law given its past. In the cycle sum, applying $P$ shifts each term forward by one place and replaces the last term by a fresh initial state, so $\pi P=\pi$. Equivalently, in the length-biased construction the uniform choice of position cancels the length bias at each occupied position, giving the same conditional transitions.

Write $P^3=\delta\lambda+(1-\delta)R$. For centered $g\in L^2(\pi)$,
\begin{equation*}
 \Var_\pi(P^3g)=(1-\delta)^2\Var_\pi(Rg)
 \le (1-\delta)^2\pi R(g^2)\le(1-\delta)\pi(g^2)\,.
\end{equation*}
In the last step we used $(1-\delta)\pi R\le\pi$. If $F$ and $H_1$ are centered square-integrable functions of the state past through time zero and the state future from time $l$, respectively, condition on the two boundary states. Setting $f(\Xi_0)=\E[F\mid\Xi_0]$ and $g(\Xi_l)=\E[H_1\mid\Xi_l]$ in the stationary chain gives
\begin{equation*}
 |\E[FH_1]|=|\langle f,P^l g\rangle_\pi|
 \le (1-\delta)^{\lfloor l/3\rfloor/2}\|F\|_2\|H_1\|_2\,.
\end{equation*}
The observations are functions of the states and inherit this bound.

\emph{The marginal obstruction.} Since $\Pp(H>y)=(1+y)^{-\alpha}$, the cycle formula gives
\begin{equation*}
 \Pp(|X_0|>x)=\frac{\E[j(1+xd_j)^{-\alpha}+(1+xd_j/|a|)^{-\alpha}]}{\E(j+1)}\,,
\end{equation*}
where $d_j=d_j(r)$ and the second term is zero at $a=0$. After multiplication by $x^\alpha$, the integrand is bounded by $j+1$. Thus
\begin{equation*}
 x^\alpha\Pp(|X_0|>x)\longrightarrow c
 =\frac{\E[(j+|a|^\alpha)d_j(r)^{-\alpha}]}{\E(j+1)}\in(0,\infty)\,.
\end{equation*}
Symmetry and $\alpha>1$ give centering. Integrating the tail yields
\begin{equation*}
 L(x)=2\int_0^x u\,\Pp(|X_0|>u)\dd u-x^2\Pp(|X_0|>x)
 \sim\frac{\alpha c}{2-\alpha}x^{2-\alpha}\,.
\end{equation*}
Since $L$ is not slowly varying, Theorem~\ref{thm:mix} rules out both $M_n/V_n\pto0$ and a Brownian functional limit under any positive scalar normalization.
\end{proof}

In the infinite-variance case of the finite-range proof, the estimate leading to~\eqref{eq:smallbad} excludes, up to negligible tilted energy, two entries larger than $\sqrt Q/b$ in magnitude more than $m$ steps apart. Hence $m+1$ positions suffice to capture at least $Q-Q/b$ of the energy. Here the number of positions in a cycle is unbounded, even though its tail is exponential. To isolate the effect of the signs, we keep every magnitude in this construction fixed.

\begin{corollary}[Identical magnitudes, different limits]\label{cor:sameenergy}
For every $1<\alpha<2$ there are two strictly stationary sequences on the same probability space with geometrically decaying maximal correlations and the same marginal law as in Theorem~\ref{thm:counter}. Their absolute values agree at every time almost surely. Their self-normalized sums converge respectively to a standard normal law and to a symmetric non-Gaussian law of variance one.
\end{corollary}

\begin{proof}
For the process just constructed put $\widetilde X_i=\epsilon_i|X_i|$, where the signs are i.i.d., symmetric and independent of the entire cycle construction. The marginal laws agree by symmetry. Integrating out the past and future signs separately shows that adjoining these signs cannot increase the maximal correlations.

For a fresh cycle the new standardized reward has the law of
\begin{equation*}
 D^\circ=\frac{\epsilon_1+\cdots+\epsilon_j+|a|\epsilon_{j+1}}{d_j(r)}\,.
\end{equation*}
It is independent of $H$, symmetric and of variance one. In particular~\eqref{eq:multiplier} holds. We use the order statistic method of LePage, Woodroofe and Zinn~\cite{LWZ}. To identify the limit at a deterministic cycle count $m$, let $\Gamma_i$ be the successive partial sums of independent mean-one exponential variables. Let $(D_i^\circ)$ be independent copies of $D^\circ$, independent of these sums. In decreasing order the $m$ amplitudes have the joint law
\begin{equation*}
 \left((\Gamma_{m+1}/\Gamma_i)^{1/\alpha}-1\right)_{i=1}^m\,.
\end{equation*}
Indeed, $(1+H)^{-\alpha}$ is uniform on $(0,1)$, and $(\Gamma_i/\Gamma_{m+1})_{i\le m}$ has density $m!$ on the ordered unit simplex, by integrating the joint exponential density over $\Gamma_{m+1}$. The ordering leaves the marks i.i.d.

Divide these amplitudes by $\Gamma_{m+1}^{1/\alpha}$ and extend by zeros. On this common probability space the resulting vectors converge almost surely in $\ell^2$ to $(\Gamma_i^{-1/\alpha})_{i\ge1}$ by domination, since $\Gamma_i/i\to1$ almost surely and $2/\alpha>1$. Conditional mean-square convergence of the corresponding marked sums gives the limit
\begin{equation}\label{eq:resigned}
 \frac{\sum_{i\ge1}\Gamma_i^{-1/\alpha}D_i^\circ}
      {(\sum_{i\ge1}\Gamma_i^{-2/\alpha})^{1/2}}\,.
\end{equation}
By~\eqref{eq:transfer} and the initial-segment argument above, this is also the limit in stationary calendar time.

Finally, conditional on $r$, the fourth moment of $D^\circ$ is $3-2(j+a^4)/d_j(r)^4$. Thus $\kappa=\E[(D^\circ)^4]-3<0$. Given the $\Gamma_i$, the variable in~\eqref{eq:resigned} is symmetric with variance one and fourth moment
\begin{equation*}
 3+\kappa\,\frac{\sum_i\Gamma_i^{-4/\alpha}}
                 {(\sum_i\Gamma_i^{-2/\alpha})^2}<3\,.
\end{equation*}
The formula follows by expanding finite sums and passing to the limit, since the conditional fourth moment of a tail is at most three times its squared conditional variance. This excludes a Gaussian law.
\end{proof}

\section{Brownian normalization from path directions}\label{sec:angular}

The counterexample fails to admit any Brownian normalization. We now characterize the existence of such a normalization for arbitrary arrays. Multiplication by a positive random scalar preserves the direction of the entire path. For Brownian motion, independent sign changes and permutations of equal time intervals preserve the law. These symmetries will identify the limiting direction.
For each row of observations form the continuous polygonal path $F_n$
through $(k/n,S_k)$, $0\le k\le n$. Work on $C_0[0,1]$, the continuous
real functions vanishing at zero with the uniform norm. Put
$d(f)=f/\|f\|_\infty$ for $f\ne0$ and $d(0)=0$. A signed dyadic
permutation $g$ cuts a path into $2^j$ consecutive equal time pieces,
translates each piece to start at zero, reorders the pieces, changes
their signs individually and concatenates them by matching endpoints.
For fixed $g$ this is an invertible continuous linear map. It acts on
directions by $f\mapsto d(gf)$. Let $d_{\rm BL}$ be the bounded
Lipschitz distance between probability laws on this path space.

\Needspace{9\baselineskip}
\begin{theorem}[A scale-free criterion]\label{thm:angular}
The following conditions are equivalent.
\begin{enumerate}
\item Some positive random variables $A_n$ give $F_n/A_n\law B$.
\item $\Pp(F_n=0)\to0$, $d(F_n)$ is tight and for each fixed signed dyadic permutation~$g$,
\begin{equation*}
 d_{\rm BL}\big(\mathcal L(d(F_n)),\mathcal L(d(gF_n))\big)\to0\,.
\end{equation*}
\item For some deterministic integers $j_n\to\infty$, $F_n/A_n\law B$ with
\begin{equation}\label{eq:dyad}
 A_n^2=\sum_{i=1}^{2^{j_n}}
   \left(F_n(i2^{-j_n})-F_n((i-1)2^{-j_n})\right)^2\,,
\end{equation}
using one on the event of zero sum.
\end{enumerate}
Any two positive random scales giving the limit have ratio tending to one in probability. The same convergence statements hold for the step paths in $J_1$, with~\eqref{eq:dyad} still computed from the interpolation.
\end{theorem}

\begin{proof}
The step and interpolated paths differ in uniform norm by at most the largest mesh increment. After division by the proposed scale this increment tends to zero in probability if either path converges to a continuous limit, by the uniform modulus of continuity in probability.
Brownian increments on disjoint equal intervals, viewed as whole
pieces, are i.i.d.\ and symmetric. This proves (1) implies (2).

Assume (2). Any limit $U$ of the directions has unit norm and
$d(gU)\stackrel{d}=U$ for every fixed $g$. We prove that this forces
$U\stackrel{d}=d(B)$. For $q=2^j$ write $x_i=U(i/q)-U((i-1)/q)$,
$D_q^2=\sum_i x_i^2$, $M_q=\max_i|x_i|$. When used as a divisor,
$D_q$ is replaced by one on its zero event. Let $g$ be uniform among
the signed permutations at this level, independent of $U$.
The oscillation of $gU$ within its pieces is bounded by the modulus
$\omega_U(1/q)$, which goes to zero almost surely. Conditionally on
$U$ the partial sums of the randomized grid increments are a martingale
when the permutation is revealed first. Consequently
\begin{equation*}
 \E\!\left[\max_{k\le q}|(gU)(k/q)|^2\mid U\right]\le4D_q^2\,.
\end{equation*}
On the other hand $\max_{k\le q}|(gU)(k/q)|/\|gU\|_\infty\pto1$,
by invariance of the direction and continuity of $U$.
If $D_q=0$ all grid values vanish, so $\Pp(D_q=0)\to0$. The conditional maximum bound and the grid approximation therefore make $\|gU\|_\infty/D_q$ tight.
Also $M_q/\|gU\|_\infty\pto0$ by the same invariance. Thus
$M_q/D_q\pto0$. The maximum within-piece oscillation divided by
$D_q$ tends to zero as well, since divided by $\|gU\|_\infty$ it is
bounded by the modulus of $d(gU)$.

Write $\pi$ for the independent random permutation. Given $U$ and
$D_q>0$, the partial energy $\sum_{i\le k} x_{\pi(i)}^2/D_q^2$ has
mean $k/q$ and variance at most $2\sum_i x_i^4/D_q^4$ by sampling
without replacement. The bound is at most $2(M_q/D_q)^2$, so its expectation tends to zero. A finite grid and monotonicity give uniform
convergence of this clock to $t$. Reveal $U,\pi$ initially and the
independent signs successively. The signed grid process divided by
$D_q$ has jumps bounded by one, maximum jump tending to zero, and
the preceding quadratic variation. The maximum jump vanishes in mean, so~\cite[Theorem~2.1(i)]{Whitt} gives the Brownian limit. The within-piece estimate
gives the same limit for $gU/D_q$. Its direction has law $U$, so the
claimed uniqueness of the direction follows.

We have proved $d(F_n)\law d(B)$. At fixed dyadic level $j$, the
normalization in~\eqref{eq:dyad} is homogeneous and continuous at paths
of nonzero grid energy. The probability of zero grid energy tends to
zero since the limiting direction has positive grid energy almost
surely. Thus the limit at this level is $B$ divided by the square root
of its grid energy. The latter energy tends to one almost surely by the
dyadic Brownian quadratic variation law (its variance is $2/2^j$).
Choosing $j_n$ to increase sufficiently slowly by a diagonal argument proves (3), which implies (1).

Finally, if $F_n/A_n$ and $F_n/C_n$ both converge to Brownian motion,
the ratios $A_n/C_n$ and their reciprocals are tight by taking norms.
Every subsequential joint limit of $(F_n/A_n,A_n/C_n)$ has the form
$(B,R)$ with $R>0$ and $RB$ also Brownian in law. On the common
probability-one event of dyadic quadratic variation one for both
paths, $R^2=1$. This proves uniqueness without any independence
assumption.
\end{proof}

The choice of $j_n$ may depend on the sequence of laws. Theorem~\ref{thm:mix} permits any admissible block length in its nondegenerate setting. For general arrays even a rule that uses the whole row cannot work uniformly across laws.

\begin{proposition}[No universal rule for Gaussian arrays]\label{prop:no-rule}
There is no single sequence of positive Borel functions of the
observations that gives a Brownian limit for every centered Gaussian
array admitting a Brownian normalization, even when for each array a valid normalization can be chosen as a constant in $\{1,\sqrt2\}$.
\end{proposition}
\begin{proof}
Let $B,B'$ be independent Brownian motions and let $P_m$ be polygonal
interpolation on the uniform grid of size $1/m$. Apply a putative
rule to the $n$ grid increments of $B$. By uniqueness its value tends
in probability to one. For fixed $m$ the law of $B+P_m B'$ is
absolutely continuous with respect to the law of $B$. Indeed on the
$m$ grid its Gaussian increment vector has doubled covariance, while
the independent residual Brownian bridges are unchanged. Absolute
continuity transfers the convergence in probability to one for the
same rule on $B+P_m B'$ at fixed $m$. Choose $m=m_n\to\infty$ slowly
enough to retain that convergence. Yet the $n$ grid interpolation of
$B+P_{m_n} B'$ converges uniformly almost surely to $B+B'$. The
correct scale is $\sqrt2$, contradicting uniqueness.
\end{proof}

\section{Conditional symmetry and the energy clock}\label{sec:clock}

With the original scale $V_n$, conditional symmetry allows us to read the functional limit from the fraction of energy accumulated over time and the behavior of the path near zero. The second condition matters because early signs can influence the size of later increments.

Let $(X_{n,k},\mathcal F_{n,k})_{1\le k\le n}$ be an adapted real array.
Assume that the conditional laws of $X_{n,k}$ and $-X_{n,k}$ given
$\mathcal F_{n,k-1}$ coincide. No moments are required. For relative tail estimates under additional conditional variance and moment assumptions, see Fan and Shao~\cite{FS}. Within a row write
$S_j=\sum_{k\le j} X_{n,k}$ and $V_j^2=\sum_{k\le j}X_{n,k}^2$. Suppose
$\Pp(V_n=0)\to0$, and define ratios with zero denominator to be zero. Put
\begin{equation*}
 W_n(t)=S_{\lfloor nt\rfloor}/V_n,\qquad
 Q_n(t)=V_{\lfloor nt\rfloor}^2/V_n^2,\qquad 0\le t\le1\,.
\end{equation*}
The clock is called linear in the limit if
\begin{equation}\label{eq:clock-linear}
 \sup_{0\le t\le1}|Q_n(t)-t|\pto0\,.
\end{equation}
Write $B$ for standard Brownian motion and $\Phi_s=\N(0,s)$ for the
centered Gaussian law of variance $s>0$. We use the $J_1$ topology.

\begin{theorem}[Clock and initial displacement]\label{thm:clock-iff}
The convergence $W_n\law B$ holds if and only if
\eqref{eq:clock-linear} holds and, for each $\eta>0$,
\begin{equation}\label{eq:clock-origin}
 \lim_{d\downarrow0}\limsup_n
 \Pp\left(\sup_{0\le t\le d}|W_n(t)|>\eta\right)=0\,.
\end{equation}
Under~\eqref{eq:clock-linear}, $W_n(1)\law\Phi_1$ holds if and only if
\eqref{eq:clock-origin} holds with $|W_n(d)|$ in place of the supremum.

More generally, under~\eqref{eq:clock-linear}, along any subsequence
on which $W_n(1)$ converges in law to $L$, there is a unique probability
measure $\nu$ with $L=\nu*\Phi_1$. Along the same subsequence, for every
$0<d<1$,
\begin{equation}\label{eq:clock-entrance}
 W_n|_{[d,1]}\law (D+B(t))_{d\le t\le 1},
 \qquad D\sim\nu,\quad D\text{ independent of }B\,.
\end{equation}
Every such $\nu$ can occur even when $|X_{n,k}|\le1$.
\end{theorem}

\begin{proof}
\emph{The process after a positive time.}
Assume~\eqref{eq:clock-linear}. Fix $0<d<1$ and set
$j=\lfloor nd\rfloor$, $R_n=V_j/\sqrt d$. Then $R_n/V_n\pto1$.
For $k>j$ the scale $R_n$ is known before step $k$. The maximum of
$|X_{n,k}|/R_n$ over these steps converges to zero in probability since
the largest jump of $Q_n$ does. Choose deterministic $e_n\downarrow0$
slowly enough that the probability of exceeding $e_n$ tends to zero.
The variables
\begin{equation*}
 \xi_{n,k}=(X_{n,k}/R_n)\1_{\{|X_{n,k}/R_n|\le e_n\}},\qquad k>j\,,
\end{equation*}
are bounded martingale differences by conditional symmetry. Their
partial sums from $j+1$ to $\lfloor nt\rfloor$ have optional quadratic
variation converging uniformly in probability to $t-d$ on $[d,1]$.
The martingale functional central limit theorem
\cite[Theorem~2.1(i)]{Whitt}, applied with time origin $d$, gives the
limit $(B(t)-B(d))_{d\le t\le1}$. Removing the truncation changes this
process with probability tending to zero.

This convergence is asymptotically independent of the initial information
$\mathcal F_{n,j}$ in the following sense. If $U_n$ is
$\mathcal F_{n,j}$-measurable and $U_n\law U$, the joint limit with the
increment process is the product law. Indeed, weight the probability
measure by $f(U_n)/\E f(U_n)$ for bounded continuous $f\ge1$. The
densities are uniformly bounded and the martingale difference property
after $j$ is preserved. The same limit theorem applies under the
weighted measures, which proves the assertion by testing products.
Multiplication of the increment process by $R_n/V_n$ preserves this
joint convergence.

\emph{Terminal laws.}
Suppose $W_n(1)\law L$ on the subsequence in question. Tightness of
$W_n(d)$ follows by subtraction of the tight increment, so that
$S_j/R_n-W_n(d)\pto0$. Taking $U_n=S_j/R_n$ on any further convergent
subsequence shows that every possible limit law $\mu_d$ of $W_n(d)$
satisfies
\begin{equation*}
 L=\mu_d*\Phi_{1-d}\,.
\end{equation*}
The Gaussian characteristic function never vanishes, so $\mu_d$ is
unique and
$\widehat\mu_d(u)=\widehat L(u)\exp((1-d)u^2/2)$.
As $d\downarrow0$ these characteristic functions have a pointwise
limit continuous at zero. L\'evy's continuity theorem gives a law
$\nu$ with $L=\nu*\Phi_1$, and $\mu_d=\nu*\Phi_d$.
The product limit just proved gives~\eqref{eq:clock-entrance}.
In particular, if $L=\Phi_1$, the value at $d$ has limiting law
$\Phi_d$. This proves necessity in the scalar assertion.
Conversely, for fixed $d$, $W_n(1)-W_n(d)\law\Phi_{1-d}$.
The scalar origin condition and convergence together give the claim
as $d\downarrow0$. The functional sufficiency follows by the same
argument with the process equal to zero up to $d$ and to
$W_n(t)-W_n(d)$ thereafter. Its uniform distance from $W_n$ is bounded
by the supremum in~\eqref{eq:clock-origin}.

\emph{Necessity of the clock condition.}
Assume $W_n\law B$. Condition~\eqref{eq:clock-origin} follows from
continuity at zero. Fix $d$ and $j$ as above and now use the past scale
$R_n=\max_{k\le j}|S_k|$. Then
$R_n/V_n\law\sup_{t\le d}|B(t)|$, which is positive and finite almost
surely. We show that the realized squared increments on a coarse
partition of $[d,1]$ approximate $1-Q_n(d)$. This step requires care
because the terminal scale is anticipative.

Let $\pi$ be a deterministic partition $d=t_0<\cdots<t_m=1$,
$j_i=\lfloor nt_i\rfloor$, and $b(k)=j_{i-1}$ for $j_{i-1}<k\le j_i$.
Set $A_k=S_{k-1}-S_{b(k)}$. On $V_n>0$ the exact error is
\begin{equation*}
 \sum_{i=1}^m(W_n(t_i)-W_n(t_{i-1}))^2-(1-Q_n(d))
 =\frac{2}{V_n^2}\sum_{k=j+1}^n A_k X_{n,k}\,.
\end{equation*}
For fixed $K>1$ and $a>0$ consider
\begin{equation*}
 Z=\frac{2}{R_n^2}\sum_{k=j+1}^n A_k X_{n,k}
 \1_{\{|A_k|\le aR_n,\ V_k^2\le K^2 R_n^2\}}\,.
\end{equation*}
The restriction on $V_k$ is even in the current increment.
Consequently the summands including the factor $2/R_n^2$ are bounded
martingale differences and $\E Z^2\le4a^2K^2$, by summing their
squares. On $V_n>0$, $K^{-1}\le R_n/V_n\le K$ and
$\max_{k>j}|A_k|\le aR_n$, the error equals $(R_n/V_n)^2 Z$.
The exceptional probability for the ratio can be made arbitrarily
small by choosing $K$ large. With $K$ fixed, choose $a$ small by
Chebyshev's inequality. The remaining exceptional probability tends
to zero in the successive limits $n\to\infty$, $|\pi|\downarrow0$,
on the stated ratio event, since $W_n$ is tight with continuous limits.
For fixed $\pi$ the coarse sum converges in law to the corresponding
Brownian sum, which tends in probability to $1-d$ as $|\pi|\downarrow0$.
Thus $Q_n(d)\pto d$. Monotonicity and a finite grid give
\eqref{eq:clock-linear}. Example~\ref{ex:clock-shift} proves the realization assertion.
\end{proof}

\begin{corollary}[A scale known at time zero]\label{cor:clock-scale}
If some positive $\mathcal F_{n,0}$-measurable $b_n$ satisfies
\begin{equation*}
 \lim_{K\to\infty}\limsup_n\Pp(V_n/b_n\notin[1/K,K])=0\,,
\end{equation*}
then~\eqref{eq:clock-linear} alone is equivalent to $W_n\law B$.
\end{corollary}
\begin{proof}
For fixed $K,d$ on the ratio event and $Q_n(d)\le 2d$ we have
$V_j^2\le 2d K^2 b_n^2$, $j=\lfloor nd\rfloor$.
The differences $(X_{n,k}/b_n)\1_{\{V_k^2\le 2d K^2 b_n^2\}}$
are centered by conditional symmetry. Doob's inequality bounds the
probability of an excursion of their partial sums above $\eta/K$
in absolute value by $8d K^4/\eta^2$. Taking $n\to\infty$, then
$d\downarrow0$ and $K\to\infty$, proves~\eqref{eq:clock-origin}.
\end{proof}

\begin{corollary}[A single comparison for stationary data]\label{cor:clock-stationary}
For a strictly stationary conditionally symmetric sequence with
$\Pp(V_n=0)\to0$, the limit $W_n\law B$ is equivalent to
\begin{equation}\label{eq:clock-half}
 V_n^2/V_{2n}^2\pto 1/2\,.
\end{equation}
If the sequence is also strongly mixing, these assertions are equivalent
to the existence of positive deterministic $c_n$ with $V_n/c_n\pto1$.
\end{corollary}
\begin{proof}
Necessity follows from Theorem~\ref{thm:clock-iff}. For sufficiency
let $E_{i,m}=V_{im}^2-V_{(i-1)m}^2$. By stationarity and
\eqref{eq:clock-half}, $E_{i+1,m}/E_{i,m}\pto1$ as $m\to\infty$ for
each $i$. Thus for fixed $q\ge2$, $V_{im}^2/E_{1,m}\pto i$
simultaneously for $0\le i\le q$. Take $m=\lceil n/q\rceil$.
Between successive grid points $im$ the error of
$V_k^2/E_{1,m}$ from $k/m$ is at most $1+o_{\Pp}(1)$ uniformly,
by monotonicity. Since $n/m\to q$, division by $V_n^2/E_{1,m}$
and then $q\to\infty$ yield~\eqref{eq:clock-linear}.

Apply Corollary~\ref{cor:clock-scale} to steps $n+1,\ldots,2n$
with their original filtration and initial scale $V_n$, replaced by
one when zero. The terminal norm divided by this scale tends to one
by~\eqref{eq:clock-half}, and the clock condition holds by stationarity.
The normalized process on this second block has the same law as $W_n$.

For strong mixing take a median $b_n$ of $E_{1,n}$, positive for
large $n$. Since $E_{3,n}/E_{1,n}\pto1$, for $0<\epsilon<1$,
\begin{equation*}
 \Pp(E_{1,n}>(1+\epsilon)b_n)\,\Pp(E_{3,n}\le b_n)
 =\Pp(E_{1,n}>(1+\epsilon)b_n,\ E_{3,n}\le b_n)+o(1)\to0\,.
\end{equation*}
The second factor is at least $1/2$. Reversing the inequalities
and using $(1-\epsilon)b_n$ similarly gives the lower tail. Thus
$c_n=\sqrt{b_n}$ works. Conversely, concentration about a deterministic
scale applies equally to both adjacent blocks by stationarity and gives
\eqref{eq:clock-half}.
\end{proof}

\begin{example}[An arbitrary initial displacement]\label{ex:clock-shift}
Let $D\sim\nu$ be independent of a simple symmetric walk $(U_k)$ and
known at time zero. Let $m=\lfloor\sqrt n\rfloor$ and choose
$1<b_n\le n^{1/8}$ tending to infinity sufficiently slowly that
\begin{equation*}
 \Pp\{\exists\, k\in\{1,\ldots,m\}:\ \operatorname{sgn}_+(D)U_k
                 \ge b_n|D|\sqrt k\}\to1\,,
\end{equation*}
where $\operatorname{sgn}_+(0)=1$. For each fixed threshold multiplier
the probability tends to one by the law of the iterated logarithm
conditional on $D$, so a diagonal choice suffices. Stop at the first such positive $k$ or at $m$ if none exists, calling the resulting time $\tau$.
Use the increments of the stopped walk up to $m$, then independent
symmetric signs multiplied by
$\sqrt{(b_n^2-1)\tau/(n-m)}$. All increments are bounded by one for large $n$, since $\tau\le m$. In the finitely many smaller rows use only independent signs. For large $n$, $V_n^2=b_n^2\tau$, $Q_n(m/n)=b_n^{-2}$ and a
linear clock on the remaining grid, giving~\eqref{eq:clock-linear}.
On a crossing, $|U_\tau/V_n-D|\le 1/b_n$ by the unit overshoot bound.
The remaining normalized increments sum to an independent standardized
simple walk times $\sqrt{1-b_n^{-2}}$. This proves the realization
claim of Theorem~\ref{thm:clock-iff}.
\end{example}

\subsection{Finite choices of the second-stage variance}

An adaptive choice of variance can preserve the normal endpoint even when the energy clock is nonlinear. Consider $2m$ observations. The first $m$ are independent symmetric
signs with standardized sum $G_m$. At the midpoint choose a state
$I_m\in\{1,\ldots,r\}$ using past data and possibly external
randomization. The next $m$ observations are fresh independent signs
multiplied by $a_{I_m}$, where the $a_i\ge0$ are distinct and finite.
Suppose $(G_m,I_m)\law(G,I)$ and put
\begin{equation*}
 p_i(x)=\Pp(I=i\mid G=x),\qquad
 \rho_i=(1+a_i^2)^{-1/2}\,.
\end{equation*}
Here $G\sim\Phi_1$. The terminal limit is
$T=\rho_I G+\sqrt{1-\rho_I^2}\,Z$, where $Z\sim\Phi_1$ is independent
of $(G,I)$. Write $P_\rho f(x)=\E f(\rho x+\sqrt{1-\rho^2}Z)$.

\begin{proposition}\label{prop:clock-ou}
The terminal limit has law $\Phi_1$ if and only if
\begin{equation}\label{eq:clock-ou}
 \sum_i P_{\rho_i}p_i=1\quad\Phi_1\text{-almost everywhere}\,.
\end{equation}
For two states this is equivalent to independence of $I$ and $G$.
For any finite number of states, if $I$ is a function of $G$, the condition is
equivalent to $I$ being constant almost surely. For three or more
states there are randomized choices dependent on $G$ giving a standard
normal terminal law. The Brownian limit with $V_{2m}$ holds exactly when
$a_I=1$ almost surely.
\end{proposition}
\begin{proof}
Exchangeability of two standard normals of correlation $\rho$ makes
$P_\rho$ self-adjoint on $L^2(\Phi_1)$. Hence the left-hand side of
\eqref{eq:clock-ou} is the density of $T$ relative to $\Phi_1$.
For the probabilists' Hermite polynomials $H_k$, the exponential
generating function gives $P_\rho H_k=\rho^k H_k$. Completeness follows
since orthogonality to all polynomials forces the entire Laplace
transform of $f\,d\Phi_1$ to vanish for $f\in L^2(\Phi_1)$.
Thus $P_\rho$ is injective for $\rho>0$. With two states,
$(P_{\rho_1}-P_{\rho_2})p_1=0$ annihilates every nonconstant Hermite
coefficient of $p_1$, proving the independence criterion.

Order the correlations increasingly. Since $P_\rho P_\sigma=P_{\rho\sigma}$,
injectivity gives
$p_r=1-\sum_{i<r}P_{\rho_i/\rho_r}p_i$. The right side is continuous
by Gaussian convolution. If $p_r$ is an indicator, this continuous
version must be constant on $\R$. Removing unused states proves the
claim for deterministic choices.

For three states take $h=\1_{(0,\infty)}$ and put
\begin{equation*}
 p_i=\tfrac13+\epsilon(P_{\rho_j}-P_{\rho_k})h,\qquad
 (i,j,k)\text{ cyclic},\quad 0<\epsilon<1/3\,.
\end{equation*}
These nonconstant probabilities sum to one and satisfy
\eqref{eq:clock-ou} by commutativity. Sampling from $p_i(G_m)$ using an
independent uniform variable realizes the claimed limit, since possible
discontinuities occur only at zero. Extra states may be left unused.
Finally $Q_{2m}(1/2)=\rho_{I_m}^2$ and the clock interpolates linearly
on the grid on either side. Apply Corollary~\ref{cor:clock-scale} with
$b_{2m}=\sqrt m$.
\end{proof}

For example, take multiplier one on $G_m\ge0$ and two otherwise.
The limiting mean is $(1/\sqrt2-1/\sqrt5)/\sqrt{2\pi}>0$.
Proposition~\ref{prop:clock-ou} rules out every nonconstant
deterministic finite-valued choice based on $G$ even if the two
signs are treated symmetrically and the limiting mean vanishes.

\section{Scalar normalizations under arbitrary dependence}\label{sec:general}

\subsection{The original sum of squares}

For arbitrary rows we first keep the denominator $V_n$. A characteristic function identity relates the signed contribution of each observation to the energy of the rest of the row.
Assume $\Pp(V_n=0)\to0$, which is necessary for a continuous scalar
limit under the zero convention. Within a row put $z_k=X_{n,k}/V_n$,
$w_k=S_k/V_n$ and $q_k=V_k^2/V_n^2$.
\begin{proposition}\label{prop:feedback}
If $\max_k|z_k|\pto0$, then $T_n\law\N(0,1)$ if and only if, for all $t\ne0$,
\begin{equation}\label{eq:feedback}
 \sum_{k=1}^n \E\left[
 z_k\exp\{it w_{k-1}-t^2(1-q_k)/2\}\right]\longrightarrow0\,.
\end{equation}
For arbitrary rows the equivalence holds if the factor $z_k$ in~\eqref{eq:feedback} is replaced by
\begin{equation*}
 \frac{e^{it z_k}-e^{-t^2z_k^2/2}}{it}\,.
\end{equation*}
\end{proposition}
\begin{proof}
Telescope $\exp\{it w_k-t^2(1-q_k)/2\}$ from $0$ to $n$.
On positive energy the endpoint difference is $e^{it T_n}-e^{-t^2/2}$.
On the zero event the telescoping difference is zero, contributing an error of $(1-e^{-t^2/2})\Pp(V_n=0)=o(1)$ when one takes expectations. This proves the
exact version by the continuity theorem for characteristic functions.
The replacement error in absolute expectation is at most
$C_t\E\sum |z_k|^3\le C_t\E\max|z_k|\to0$.
\end{proof}
For conditionally symmetric increments define $\mathcal H_k$ by
adjoining $|X_{n,k}|$ to the past sigma field. Given $\mathcal H_k$ and
a nonzero magnitude, denote by $K_k^\pm$ the conditional laws of $V_n$
under the two current signs. The $k$th term of~\eqref{eq:feedback} is
\begin{equation*}
 \frac12\E\!\int \frac{|X_{n,k}|}{v}
 \exp\!\left\{it S_{k-1}/v-\tfrac12t^2(1-V_k^2/v^2)\right\}
 (K_k^+-K_k^-)(\dd v)\,,
\end{equation*}
with zero contribution at zero magnitude. Thus equality of the two conditional laws is sufficient under negligibility. Cancellations across terms are possible, as in Proposition~\ref{prop:clock-ou}.

\subsection{Divisors based on a prescribed statistic}

A useful restriction is to specify a Borel statistic $Z_n$ of the row,
with values in a standard Borel space, and allow divisors
\begin{equation}\label{eq:divclass}
 A_n=V_n/a_n(Z_n),\qquad 0<a_n(z)<\infty\,,
\end{equation}
where $a_n$ is Borel. Set $A_n=1$ when $V_n=0$. No auxiliary randomization is allowed.
For instance, $Z_n=(X_{n,k}^2/V_n^2)_{k\le n}$ gives all positive divisors homogeneous of degree one that ignore coordinate signs on nonzero rows.
Using the energy fractions of a partition into blocks restricts the available information
further. The problem is whether an admissible divisor exists for the
given sequence of laws. The criterion uses the conditional law of $T_n$ given $Z_n$.

Fix a countable sequence of continuous compactly supported tests
$f_i:\R\to[-1,1]$ dense in the unit ball of $C_0(\R)$ in the
supremum norm, for example rational polygonal functions. Here $C_0(\R)$
means functions vanishing at infinity. Convergence of all test
integrals to those of a probability implies weak convergence, by
compact cutoff functions. For $d\ge1$ put $f=(f_1,\ldots,f_d)$,
$v=\E f(G)$ for standard normal $G$, and let
\begin{equation*}
 \mu_n=\mathcal L(Z_n),\qquad
 m_n(z,a)=\E[f(aT_n)\mid Z_n=z]\qquad(a>0)\,.
\end{equation*}
Use one regular conditional law of $T_n$ given $Z_n$ for all $a$. Its integrals
are continuous in $a$, so suprema over positive rational $a$ suffice.

\begin{theorem}[Information-restricted divisors]\label{thm:information}
If $\sup_z\mu_n\{z\}\to0$, the existence of divisors
\eqref{eq:divclass} with $S_n/A_n\law\N(0,1)$ is equivalent to
\begin{equation}\label{eq:support}
 \liminf_n\int\sup_{a>0} c\cdot m_n(z,a)\dd\mu_n(z)
 \ \ge\ c\cdot v\qquad(d\ge1,\ c\in\R^d)\,.
\end{equation}
For general $\mu_n$, separate the finite set
$J=J_{n,\delta}=\{z:\mu_n\{z\}>\delta\}$. The exact criterion is,
for every $d$,
\begin{equation}\label{eq:atomic}
 \begin{aligned}
 &\limsup_{\delta\downarrow0}\limsup_{n\to\infty}
 \inf_{(a_z>0)_{z\in J}}\ \sup_{\|c\|_2\le1}
 \bigg[ c\cdot v-\sum_{z\in J}\mu_n\{z\}\,c\cdot m_n(z,a_z)\\
 &\hspace{43mm} -\int_{J^c}\sup_{a>0} c\cdot m_n(z,a)\dd\mu_n(z)
 \bigg]=0\,.
 \end{aligned}
\end{equation}
The inner value is nonnegative. The finite-dimensional tests require
no search over measurable functions on the complement of $J$.
\end{theorem}
\begin{proof}
Fix $n,d,\delta$. For Borel rules $a$ take the vectors
$\int_{J^c}m_n(z,a(z))\dd\mu_n(z)$ and denote their closed convex hull by $K$. Its support function is the last integral in~\eqref{eq:atomic}.
Indeed choose the first rational in an enumeration that is within
$\varepsilon$ of the pointwise supremum. This is a Borel choice.
By projection onto a nonempty closed convex set, the supremum over
the unit ball is exactly the Euclidean distance from the remaining
target to $K$. Necessity follows by using the actual scale on $J$.

For sufficiency approximate a point of $K$ by a finite convex
combination of attainable vectors. Partition $J^c$ into Borel cells of
mass at most $\delta$, taking each remaining atom separately and
splitting the nonatomic part by a uniform coordinate. Independently
on each cell select one of the finitely many rules with probabilities
given by the convex coefficients. The vector integral has the desired
convex combination as mean. Its mean squared deviation is at most
$d\sum_{\rm cells}\mu_n(\mathrm{cell})^2\le d\delta$, by independence
and the coordinate bounds. Fix one outcome achieving at most this
error. The resulting rule is Borel and deterministic. Sending the approximation error to zero shows that the distance to the attainable test vectors is at most the inner infimum in~\eqref{eq:atomic} plus $\sqrt{d\delta}$. Taking the indicated limits makes this distance tend to zero for every fixed $d$. A diagonal choice gives one sequence
of rules for all tests.

When the largest atom vanishes we can take $J$ empty for every fixed
$\delta$ and large $n$. In~\eqref{eq:support} the functions of $c$
are uniformly Lipschitz for fixed $d$, so a finite net in the unit
ball makes the condition uniform. This is precisely~\eqref{eq:atomic}.
\end{proof}

\subsection{Divisors based on the whole row}

\begin{proposition}\label{prop:unrestricted}
Let $\mathbf X_n$ be the entire data row. There exist positive finite
Borel functions $A_n=A_n(\mathbf X_n)$ giving a standard normal endpoint
if and only if
\begin{equation*}
 \Pp(S_n>0)\to\tfrac12,\qquad \Pp(S_n<0)\to\tfrac12,\qquad
 \sup_x\Pp(\mathbf X_n=x)\to0\,.
\end{equation*}
There is no single choice of functions that works for every sequence
of row laws satisfying these three tests.
\end{proposition}
\begin{proof}
Positivity preserves sign and a deterministic map cannot split an
atom. Weak convergence to a continuous distribution implies that the
largest atom tends to zero by uniform convergence of distribution
functions. Conversely, for large $n$ on each nonzero sign encode the row injectively
by a Borel real variable. For its distribution function $F$ conditional
on that sign, the midrank $(F(y-)+F(y))/2$ at the observed code $y$
is asymptotically uniform. In fact a randomized rank uniform on
$[F(y-),F(y)]$ is exactly uniform and differs by at most the largest
conditional atom. Apply the half-normal quantile to the midrank,
retaining the sign, and denote the resulting absolute value by $R$.
Exceptional ranks zero or one may be replaced by $1/2$. The choice
$A_n=|S_n|/R$ works on nonzero sums. Set $A_n=1$ otherwise.

For any proposed law-independent rule, partition $[-\pi/2,\pi/2]$, containing the range of
$\arctan(S_n/A_n)$, into finitely many intervals of length at most $1/n$.
Among the uncountably many positive-sum rows some interval contains
the values produced by at least $n$ distinct rows.
Do the same for negative sums. Assign mass $1/(2n)$ to each selected
row. The three conditions hold but some subsequential arctangent
limit has at most two atoms and total mass one on them. This precludes
normal convergence.
\end{proof}

The rank construction uses the population law. For the fixed divisor $V_n$, Corollary~\ref{cor:sameenergy} shows that even the full sequence of magnitudes and a geometric mixing bound leave the effect of the signs undetermined.

\end{document}